\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1.08in,top=1in,bottom=1in,footskip=29pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage{tikz}
\usepackage{enumitem,needspace}
\usepackage[font=small,labelfont=bf,labelsep=period]{caption}
\usepackage[unicode,hidelinks]{hyperref}
\hypersetup{pdftitle={Convex-Hull Stability of the gamma-2 Functional and Hilbert Space Structure},
 pdfauthor={Helen W. J. Zhang and Chengdong Zhao}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\numberwithin{equation}{section}
\newcommand{\C}{\mathfrak C}
\newcommand{\EE}{\mathfrak E}
\newcommand{\R}{\mathbb R}

\newcommand{\E}{\mathbb E}
\newcommand{\Pp}{\mathbb P}
\DeclareMathOperator{\conv}{conv}

\DeclareMathOperator{\diam}{diam}
\DeclareMathOperator{\Rad}{Rad}

\DeclareMathOperator{\vol}{vol}

\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2.2em,itemsep=2pt,topsep=5pt}
\author{Helen W. J. Zhang \and Chengdong Zhao}
\begin{document}
\begin{center}
{\LARGE\bfseries Convex-Hull Stability of the \(\boldsymbol{\gamma_2}\)-Functional\\[4pt]
and Hilbert Space Structure\par}
\vspace{14pt}
\begin{minipage}[t]{.49\textwidth}\centering
{\large Helen W. J. Zhang}\\[3pt]
\small School of Mathematics,\\
Hunan University\\
Changsha, Hunan 410082, China\\
\texttt{helenzhang@hnu.edu.cn}
\end{minipage}\hfill
\begin{minipage}[t]{.51\textwidth}\centering
{\large Chengdong Zhao}\\[3pt]
\small School of Mathematics and Statistics,\\
Central South University\\
Changsha, Hunan 410083, China\\
\texttt{cdzhao@csu.edu.cn}
\end{minipage}
\end{center}
\begin{abstract}
In a Hilbert space, passing from a set to its convex hull increases
Talagrand's \(\gamma_2\)-functional by at most an absolute factor.
In Problem~7.2 of \emph{The Status of my favorite problems}, Talagrand
asked whether every normed space satisfying this inequality with a
space-dependent constant admits a bi-Lipschitz embedding into a Hilbert
space. We give a negative answer. We construct a \(2\)-smooth
space in which the inequality holds and the cotype index is two
but is not attained. Its finite-dimensional summands have
uniformly bounded stability constants and unbounded Euclidean
distortion. We determine which multiplicities of these summands
preserve the inequality. More generally, we characterize convex-hull
stability for Hilbertian sums of finite-dimensional \(\ell_p\) spaces with
varying \(p\ge2\). For an arbitrary Banach space \(X\), stability of
\(\ell_2(X)\) is equivalent to \(X\) being isomorphic to a Hilbert
space. We also give an alternative geometric proof of the Hilbert space inequality
in Problem~7.1 using support functions of the cells of a partition.
\end{abstract}
\smallskip
{\small\noindent\textbf{2020 Mathematics Subject Classification.}
Primary 46B20. Secondary 46B07, 46B09, 46B45, 60G15.\par
\par}

\section{Introduction and main results}\label{sec:intro}

Talagrand traces the origins of generic chaining and of the functional
\(\gamma_2\) to a question about convex hulls
\cite[Section 7, footnote 17]{Status}. Let \(T\) be a finite subset of a
Hilbert space \(H\) and let \(g\) be a standard Gaussian vector in
its linear span. Since a linear functional has the same supremum
on \(T\) and on its convex hull, the majorizing measure theorem
\cite[Theorem 2.10.1]{Tal} gives
\begin{equation}\label{eq:first}
 \gamma_2(\conv T)
 \asymp \E\sup_{x\in\conv T}\langle g,x\rangle
 =\E\sup_{t\in T}\langle g,t\rangle
 \asymp \gamma_2(T).
\end{equation}
The two terms at the ends of this display are defined entirely in
terms of distances. How can one pass from partitions of \(T\) to
partitions of \(\conv T\)?

As Talagrand observes in \cite[pp.~9--10]{Korea}, the general theory
of Gaussian suprema can leave the combinatorics of specific examples
unexplained. Compare a maximal \(1/4\)-separated subset
of the unit ball of \(\R^n\) with an orthonormal system of the same
cardinality. Every bijection between them is bi-Lipschitz with
absolute constants, yet the first hull contains the ball of radius
\(3/4\) and the second is a simplex. Indeed, every unit vector \(u\)
is within \(1/4\) of some point \(t\) of the first set, so
\(\langle u,t\rangle\ge3/4\).
Talagrand gives this example in \cite[Section 7]{Status}, where
he asks for a purely geometric proof of the inequality
\(\gamma_2(\conv T)\lesssim\gamma_2(T)\) in Problem~7.1.

Which properties of the norm are needed? Talagrand proposed
\(2\)-smoothness, first for vectors of prescribed lengths
\cite[Problem 8.1]{T96} and subsequently for general sets
\cite[Research Problem 2.11.3]{Tal}. In \cite{ZZ} we showed that
the inequality fails in every \(\ell_p\) and \(L_p[0,1]\) with
\(2<p<\infty\), even if one replaces \(\gamma_2(T)\) on the right
by \(\diam T\sqrt{\log|T|}\).

For a normed space \(X\) put
\[
 \C_X=\sup_T\frac{\gamma_2(\conv T)}{\gamma_2(T)},\qquad
 \EE_X=\sup_T\frac{\gamma_2(\conv T)}
                      {\diam T\sqrt{\log|T|}},
\]
where both suprema are over \(T\subset X\) with \(2\le |T|<\infty\).
We call \(X\) stable if \(\C_X<\infty\).
Talagrand then asked us whether stability characterizes Hilbert
spaces up to isomorphism \cite[Section 4]{ZZ}. The question appears in metric form in
\cite[Problem 7.2]{Status}. Does every stable normed space admit a
bi-Lipschitz embedding into a Hilbert space? In footnote~19 he also
asks whether a bound on \(\C_X\) in finite dimensions gives a bound
on the Banach--Mazur distance to Euclidean space.

By \cite[Corollary 1.2]{ZZ}, even \(\EE_X<\infty\) implies that \(X\)
has cotype \(q\) for every \(q>2\). In a \(2\)-smooth space, cotype
\(2\) would suffice for an affirmative answer by Kwapie\'n's theorem
\cite{Kwapien}. The issue is whether the cotype index is attained.
We answer Problem~7.2 and its finite-dimensional version in the negative.

\begin{theorem}\label{thm:main}
For \(j\ge1\) let
\[
 p_j=2+\frac{2}{2j+1},\qquad d_j=2^{4j(j+1)},\qquad
 E_j=\ell_{p_j}^{d_j},\qquad X=\left(\bigoplus_{j\ge1}E_j\right)_2 .
\]
Then \(X\) is \(2\)-smooth and \(\C_X<\infty\). It has cotype \(q\)
for every \(q>2\), fails cotype \(2\), and admits no bi-Lipschitz
embedding into a Hilbert space. The spaces \(E_j\) satisfy
\(\C_{E_j}\le\C_X\), while the least distortion of a bi-Lipschitz
embedding of \(E_j\) into a Hilbert space and its Banach--Mazur
distance to \(\ell_2^{d_j}\) are both \(2^j\).
\end{theorem}

To see the reason for the choice of parameters, put
\(\delta_p=1/2-1/p\). In \(\ell_p^d\) the coordinate vectors alone
give a lower bound \(d^{\delta_p}\) on the cotype \(2\) constant.
The example in Section~\ref{sec:lower} uses exponentially many
coordinates in the number of scales, giving
\(\C_{\ell_p^d}\gtrsim(\log(2d))^{\delta_p}\).
For the blocks in Theorem~\ref{thm:main} these two quantities are
\[
 d_j^{\delta_{p_j}}=2^j,\qquad
 (\log(2d_j))^{\delta_{p_j}}=(2j+1)^{1/(2(j+1))}.
\]
The second tends to one. We need an upper bound that remains
uniform as \(p\) decreases to two. We must also control sets whose
points have components in many different summands.

To see why the latter matters, let \(M=(M_j)\) be a sequence of
positive integers and put
\[
 X(M)=\left(\bigoplus_{j\ge1}\ell_2^{M_j}(E_j)\right)_2.
\]
The type \(2\) constant and every cotype constant of \(X(M)\)
are independent of \(M\). We prove in Theorem~\ref{thm:repeat} that
\begin{equation}\label{eq:threshold}
 \C_{X(M)}<\infty\quad\Longleftrightarrow\quad
 \log\log(4M_j)=O(j).
\end{equation}
Convex-hull stability is sensitive both to the geometry of
finite-dimensional subspaces and to the multiplicity with which
their geometry can be realized in the ambient space.

For general Hilbertian sums of finite-dimensional \(\ell_p\) spaces,
\(2\le p\le\infty\), Theorem~\ref{thm:blocks} gives a criterion
involving the size of each block and the number of blocks which
can accommodate a common configuration of vectors.

Every \(X(M)\) embeds isometrically in \(\ell_2(X)\). Thus
\eqref{eq:threshold} shows that \(\ell_2(X)\) fails to be stable.
We say that \(Z\) is stable under Hilbertian sums if
\(\C_{\ell_2(Z)}<\infty\), or equivalently if
\(\sup_m\C_{\ell_2^m(Z)}<\infty\), by the observation following
Lemma~\ref{lem:transfer}.

\needspace{10\baselineskip}
\begin{theorem}\label{thm:character}
For every Banach space \(Z\) the following are equivalent.
\begin{enumerate}
\item \(Z\) is isomorphic to a Hilbert space.
\item \(\C_{\ell_2(Z)}<\infty\).
\item \(\sup_m\EE_{\Rad_m(Z)}<\infty\), where \(\Rad_m(Z)\)
is the subspace of \(L_2(\{-1,1\}^m;Z)\) consisting of the sums
\(\sum_{i=1}^m\varepsilon_i z_i\) with the uniform measure on the cube.
\end{enumerate}
\end{theorem}

Convex-hull stability does not characterize Hilbert spaces.
Stability under Hilbertian sums does. To deduce (i) from (iii) we use
two choices of vertices in the same space of Rademacher sums. In
one, the norm of a vertex is a Rademacher average and distances in
the hull detect the norms of the individual vectors. In the other,
the vertices are individual vectors and the distances in the hull
detect a Rademacher average. These give, respectively, cotype \(2\)
and type \(2\). Theorem~\ref{thm:rad} makes both tests quantitative.

We describe the estimates used in the proof of Theorem~\ref{thm:main}.
For \(2<p<\infty\) we obtain
\begin{equation}\label{eq:mainrate}
 (\log(2d))^{\delta_p}\lesssim\EE_{\ell_p^d}
 \lesssim\C_{\ell_p^d}
 \lesssim_p\big(\log(2d)\log\log(4d)\big)^{\delta_p}.
\end{equation}
The same bounds hold with \(d\) replaced by \(N\) for sets of at
most \(N\) points in \(\ell_p\). The lower estimate doubles the
exponent in \cite[Corollary 1.2]{ZZ}. In that construction one
chooses a position independently in each of \(r\) rows. A single
index can specify all the positions and still give exactly the
same average in each row. This reduces the logarithm of the number
of vertices from order \(r^2\) to order \(r\).
It remains open whether the iterated logarithm in the upper bound
can be removed. At the endpoint we obtain
\(\C_{\ell_\infty^d}\asymp\log(2d)\).

For the upper estimate we first prove
\(\C_Y\lesssim T_2(Y)\sqrt{\log(2\dim Y)}\) in every finite-dimensional
space \(Y\). We write each point of a hull of weighted atoms as the mean
of a distribution on rescaled atoms. Both its entropy and its second
moment are bounded by absolute constants. The separation of the
children at a node of a tree gives a lower bound on the information
that one sample carries about the child. These bounds add along the
tree. To pass to \(\ell_p^d\), we group the coordinates of each atom
according to size. This gives a Euclidean component
and a remainder in an \(\ell_u\) space with \(u>p\). The decisive
point for the direct sum is that the Euclidean components of
\emph{all} the blocks can be treated in one application of the
Hilbert space inequality.

We begin with that inequality. Zhivotovskiy
\cite[Theorem 4 and Examples 6--7]{Zh} gave a geometric proof
of the estimate in Problem~7.1. His construction uses metric
projections onto the hull. We retain the idea of covering part
of each cell and leaving the remainder as a single child.
Our criterion for covering a point is a comparison of the support
functions of the current cell and of a small patch about the point.
A translation argument covers the points where the loss in mean
width is small. Along each path a subsequence of the remaining
losses telescopes and controls the full cost. The same argument
gives a geometric proof of the
product bound asked for in \cite[Section 7, p.~18]{Status}. We use
it to combine the remainders in the preceding construction.
Section~\ref{sec:failure} also gives a direct geometric proof of
stability for the non-Hilbert space in Theorem~\ref{thm:main}.

\medskip
All normed spaces are real and nonzero. We use closed balls and algebraic
convex hulls. Logarithms are to base two. We write \(a\lesssim b\)
if \(a\le Cb\) for an absolute constant \(C\), and \(a\asymp b\)
if both inequalities hold. Subscripts indicate permitted dependence.

An admissible sequence on a metric space \(S\) consists of refining
partitions \(\mathcal A_n\) with \(\mathcal A_0=\{S\}\) and
\(|\mathcal A_n|\le2^{2^n}\) for \(n\ge1\). With \(\mathcal A_n(x)\)
the cell containing \(x\), we use the normalization of
\cite[Section 2.7]{Tal},
\[
 \gamma_2(S)=\inf_{(\mathcal A_n)}\sup_{x\in S}
       \sum_{n\ge0}2^{n/2}\diam\mathcal A_n(x).
\]
The supremum is the cost of the sequence. Restricting partitions
gives monotonicity under inclusion. Using singletons as soon as
they are allowed gives, for \(2\le |T|<\infty\),
\begin{equation}\label{eq:finitebound}
 \diam T\le\gamma_2(T)\lesssim\diam T\sqrt{\log|T|}.
\end{equation}
Write \(\C_X(N)\) and \(\EE_X(N)\) for the two suprema restricted
to \(|T|\le N\). Thus \(\EE_X(N)\lesssim\C_X(N)\). Translating one
point to zero and dividing by the diameter shows that \(\EE_X(N)\)
is equivalent, up to a factor of two, to the supremum over \(T\subset
B_X\) with the diameter omitted.

For a finite sequence \((x_i)_{i=1}^n\) in \(X\) let
\(R(x_1,\ldots,x_n)=(\E\|\sum_i\varepsilon_i x_i\|^2)^{1/2}\),
where the \(\varepsilon_i\) are independent symmetric signs.
The type \(2\) and cotype \(q\) constants are the least constants in
\[
 R((x_i))\le T_2(X)\left(\sum_i\|x_i\|^2\right)^{1/2},
 \qquad
 \left(\sum_i\|x_i\|^q\right)^{1/q}\le C_q(X)R((x_i)).
\]
Put \(q_X=\inf\{q\ge2:C_q(X)<\infty\}\), with \(\inf\varnothing=\infty\).
We say that \(X\) is \(2\)-smooth if for some \(D<\infty\)
\[
 \tfrac12\big(\|x+y\|^2+\|x-y\|^2\big)\le\|x\|^2+D^2\|y\|^2
 \qquad(x,y\in X).
\]
Iteration gives \(T_2(X)\le D\).

\section{The geometry of convex hulls and products}\label{sec:geom}

For a bounded nonempty set \(A\subset\R^d\) let
\[
 h_A(z)=\sup_{x\in A}\langle z,x\rangle,\qquad
 w_A(z)=h_A(z)+h_A(-z).
\]
We will use the width in two ways. The widths of the whole set and
its convex hull agree in every direction. Inside a cell of a partition,
the loss of support on passing to a small neighborhood will tell us
which points to cover at the next step.

\begin{theorem}\label{thm:geometric}
Let \(T_1,\ldots,T_m\) be nonempty subsets of a Hilbert space. Then
\[
 \gamma_2\left(\sum_{i=1}^m \conv T_i\right)
 \lesssim \sum_{i=1}^m\gamma_2(T_i).
\]
For finite \(T_i\) the proof constructs partitions of the sum of the
hulls from finite-cost admissible sequences on the \(T_i\).
\end{theorem}

Taking one summand gives the geometric proof asked for in
\cite[Problem 7.1]{Status} and \cite[Research Problem 2.11.2]{Tal}.
The sum answers the corresponding request in
\cite[Research Problems 2.11.13 and 2.11.14]{Tal}, since a set of
\(M\ge2\) unit vectors has cost at most \(C\sqrt{\log M}\).
See also Zhivotovskiy \cite[Theorem 4 and Examples 6--7]{Zh}.

We recall two facts about partitions. The first is
\begin{equation}\label{eq:finite}
 \gamma_2(S)=\sup\{\gamma_2(F): \varnothing\ne F\subset S,\ |F|<\infty\}.
\end{equation}
Indeed, represent a partition by assigning to each point a label from a fixed
finite alphabet of the allowed size. In the compact product of these alphabets
over all levels and points, refinement is a closed condition. To bound the cost
by \(L\), impose, for every \(x\), every \(n\) and all \(u_s,v_s\) having the
same level-\(s\) label as \(x\), the conditions
\(\sum_{s=0}^n2^{s/2}d(u_s,v_s)\le L\).
Each implication involves finitely many labels and is closed. If \(L\)
exceeds the right side of \eqref{eq:finite}, every finite subsystem is
satisfiable. Compactness and then the supremum over the pairs give the claim.
In particular a bound on finite subsets also passes to the closure, by
approximating each finite family by distinct nearby points and comparing
its finitely many nonzero distances.

The second fact will be used twice in this section.
It allows for one exceptional child when subdividing a cell.

\begin{lemma}\label{lem:path}
Let \(A_0\supset\cdots\supset A_N\) contain \(x\), write \(D_s=\diam A_s\)
and put \(a_s=2^{s/2}D_s\). Suppose that \(D_{s+1}\le D_s/4\) for
\(0\le s<N\) outside a set \(I\) of indices. For each \(0<\beta<1\)
there is \(J\subset I\) such that
\[
 A_t\subset A_s\cap B(x,\beta D_s)\quad(s<t,\ s,t\in J),
 \qquad \sum_{s=0}^N a_s\lesssim_\beta a_0+\sum_{s\in J}a_s .
\]
\end{lemma}

\begin{proof}
Since \(a_{s+1}\le a_s/2\) off \(I\) and \(a_{s+1}\le2a_s\) everywhere,
summing gives \(\sum a_s\le 2a_0+3\sum_{s\in I}a_s\).
Read \(I\) backwards, keeping its last index if it is nonempty. Having
last kept \(t\), keep \(s<t\) if \(A_t\subset B(x,\beta D_s)\).
Otherwise \(D_t>\beta D_s\), so \(a_s\le\beta^{-1}2^{(s-t)/2}a_t\).
Summation over the discarded indices proves the assertion.
\end{proof}

We work in a common ambient Euclidean space of dimension \(d\ge1\).
Write \(B=\sqrt d\,B_2^d\), let \(\nu(E)=\vol(E)/\vol(B)\)
for measurable \(E\subset\R^d\), and set
\[
 W(A)=\int_B w_A(z)\,d\nu(z).
\]
All constants in the comparison with \(W\) below are independent of
the ambient dimension. In particular, \(A\) may lie in a proper subspace.
The elementary estimate
\begin{equation}\label{eq:cap}
 \nu\{z\in B:|\langle z,e\rangle|>t\}\le 2\exp(-t^2/2)
 \qquad (\|e\|_2=1,\ t\ge0)
\end{equation}
follows by translating the positive cap by \(-te\). It then lies in the
ball of radius \((d-t^2)^{1/2}\) if \(t<\sqrt d\), and is empty otherwise.

\begin{lemma}\label{lem:directions}
For every nonempty bounded \(A\subset\R^d\),
\(\diam A\lesssim W(A)\). For finite \(T\subset\R^d\), every
admissible sequence of finite cost \(L\) on \(T\) gives \(W(T)\lesssim L\).
\end{lemma}

\begin{proof}
For a unit vector \(e\), the slab \(|\langle z,e\rangle|\le1/4\)
occupies at most half of \(B\). Indeed the section at height \(u\)
for \(|u|\le1\) has at least half the central volume, by
\((1-1/d)^{(d-1)/2}\ge1/2\) for \(d\ge2\). The case \(d=1\) is
immediate. Apply this to the direction of any chord \(x-y\) of \(A\),
using \(w_A(z)\ge|\langle z,x-y\rangle|\).

For the second assertion choose a representative in each cell. A path
ends at a singleton since \(T\) is finite and the cost is finite.
For every \(s\ge1\) there are at most \(2^{2^s}\) differences \(v\)
of representatives of a child at level \(s\) and its parent.
For \(k=1,2,\ldots\), let \(E_k\) be the union of the caps in \(B\)
where some such difference at some level satisfies
\[
 |\langle z,v\rangle|>4k\,2^{s/2}\|v\|_2 .
\]
By \eqref{eq:cap},
\(\nu(E_k)\le\sum_{s\ge1}2^{1+2^s}\exp(-8k^2 2^s)\le2^{-k-2}\).
For \(z\in B\setminus E_k\), summing along any two paths from the
common root gives \(w_T(z)\le8\sqrt2\,kL\). The caps are nested in
\(k\), so \(W(T)\le8\sqrt2\,L(1+\sum_{k\ge1}\nu(E_k))\).
\end{proof}

We next construct partitions of a bounded set \(F\subset\R^d\).
Fix \(\beta=\eta=2^{-16}\). For \(x\) in a cell \(A\subset F\)
of diameter \(D>0\), put \(A_x=A\cap B(x,\beta D)\). Consider
the loss in width when we restrict attention to this small patch,
\[
 W(A)-W(A_x)=2\int_B f_x(z)\,d\nu(z),
 \qquad f_x=h_A-h_{A_x}\ge0 .
\]
At scale \(M\) we can leave \(x\) uncovered if the loss controls
the term \(\sqrt M D\) in the chaining sum. Call \(x\)
good if \(W(A)-W(A_x)\le\eta\sqrt M D\). It is these points
that we have to cover.

\begin{lemma}\label{lem:pack}
For integers \(M\ge32\) the good points can be covered by fewer than
\(2^M\) balls of radius \(D/8\).
\end{lemma}

\begin{proof}
Suppose there are \(2^M\) good points \(x_i\) at mutual distances
greater than \(D/8\). Write \(u_i=x_i-x_1\),
\(\tau=\sqrt M/(32D)\) and \(v_i=\tau u_i\).
For each \(i\) the set
\[
 E_i=\{z\in B:f_{x_i}(z)\le\eta\sqrt M D\}
\]
has relative volume at least \(1/2\), by the integral identity above.
We claim that the translates \(E_i+v_i\) are disjoint. To compare
patches after translation, use the functions
\[
 Q_i(y)=h_{A_{x_i}}(y)-\tfrac{\tau}{2}\|u_i\|_2^2 .
\]
The quadratic correction makes the gain in a comparison depend only
on the distance between the two centers. Indeed, if \(z\in E_i\)
and \(j\ne i\), then
\begin{align*}
 Q_i(z+v_i)-Q_j(z+v_i)
 &\ge -\eta\sqrt M D+\langle v_i,x_i-x_j\rangle
       -2\beta D\|v_i\|_2-\tfrac{\tau}{2}
        \big(\|u_i\|_2^2-\|u_j\|_2^2\big)\\
 &\ge \tfrac{\tau}{2}\|x_i-x_j\|_2^2
       -(\eta+\beta/16)\sqrt M D>0 .
\end{align*}
The first line uses the fact that every point of a patch lies within
\(\beta D\) of its center. Thus the translated sets are disjoint.

Restrict \(E_i\) further by
\(|\langle z,v_i\rangle|\le4\|v_i\|_2\). By \eqref{eq:cap} each set
still has relative volume at least \(1/2-2e^{-8}>3/8\).
On this set,
\[
 \|z+v_i\|_2^2\le d+\sqrt M/4+M/1024\le d+M/16.
\]
Consequently \((3/8)2^M\le(1+M/(16d))^{d/2}\le e^{M/32}\),
a contradiction. A maximal separated family gives the cover.
\end{proof}

Figure~\ref{fig:translate} illustrates the translation for two patches.
Take two equal balls of radius \(\beta D\) centered at
\(x_1=-ae_1\) and \(x_2=ae_1\), with union \(A\) of diameter
\(D=2a+2\beta D\). Their common radial term cancels from the support
differences, giving \(f_{x_1}(z)=2a\max\{z_1,0\}\) and
\(f_{x_2}(z)=2a\max\{-z_1,0\}\). With
\(b=\eta\sqrt M D/(2a)<\tau a\), the two tests overlap on a strip.
The correction in \(Q_i\) places the separating plane halfway between
the translated centers in the space of directions.

\begin{figure}[htb]
\centering
\begin{tikzpicture}[x=1.15cm,y=1.15cm,font=\small]
 \begin{scope}
  \clip (0,0) circle (1);
  \fill[black!12] (-1,-1) rectangle (.17,1);
  \fill[black!22] (-.17,-1) rectangle (1,1);
  \fill[black!43] (-.17,-1) rectangle (.17,1);
  \draw[thin] (-.17,-1)--(-.17,1) (.17,-1)--(.17,1);
 \end{scope}
 \draw (0,0) circle (1);
 \node at (-.55,0) {\(E_1\)};
 \node at (.55,0) {\(E_2\)};
 \node[above,anchor=south east,inner sep=1pt] at (-.17,1) {\(-b\)};
 \node[above,anchor=south west,inner sep=1pt] at (.17,1) {\(b\)};
 \draw[->] (1.45,0)--(3.85,0) node[midway,above=2pt]{\(E_2\mapsto E_2+v_2\)};
 \begin{scope}[xshift=6.24cm]
  \draw[black!55,dashed] (0,0) circle (1) (1.10,0) circle (1);
  \begin{scope}
   \clip (0,0) circle (1);
   \fill[black!12] (-1,-1) rectangle (.17,1);
   \draw (.17,-1)--(.17,1);
  \end{scope}
  \draw (.17,.98544) arc (80.21:279.79:1);
  \begin{scope}
   \clip (1.10,0) circle (1);
   \fill[black!22] (.93,-1) rectangle (2.1,1);
   \draw (.93,-1)--(.93,1);
  \end{scope}
  \draw (.93,-.98544) arc (260.21:459.79:1);
  \draw[densely dotted,thick] (.55,-1.03)--(.55,1.03)
   node[above,inner sep=1pt]{\(y_1=\tau a\)};
  \node at (-.4,0) {\(E_1\)};
  \node at (1.47,0) {\(E_2+v_2\)};
 \end{scope}
\end{tikzpicture}
\caption{Translation separates the two sets of directions. On the left \(E_1\) is given by \(z_1\le b\) and \(E_2\)
by \(z_1\ge-b\). On the right \(v_1=0\) and \(v_2=2\tau a e_1\).
The dotted line is where \(Q_1=Q_2\). The strip is enlarged for clarity.}
\label{fig:translate}
\end{figure}

\begin{proof}[Proof of Theorem~\ref{thm:geometric}]
We first show that
\begin{equation}\label{eq:ballwidth}
 \gamma_2(F)\lesssim W(F)
\end{equation}
for every bounded nonempty \(F\subset\R^d\). Start with the single
cell \(F\). At step \(s\) put \(M=2^s\).
Leave the partition unchanged for \(s<5\). Thereafter, in every
nonsingleton cell, take the cover of Lemma~\ref{lem:pack}, assign
covered points to the first ball containing them and keep the
uncovered remainder as one child. The cells inside balls have diameter
at most a quarter of the old diameter. After \(s\) steps the number of
cells is at most \(\prod_{j<s}2^{2^j}\le 2^{2^s}\).

Fix \(x\in F\) and a finite initial segment of its path \(A_s\).
Apply Lemma~\ref{lem:path} with the first five steps and the steps
entering a remainder as exceptional indices. The first five terms
cost \(O(W(F))\) by Lemma~\ref{lem:directions}. For any other retained
index \(s\), put \(P_s=A_s\cap B(x,\beta D_s)\). Since \(x\)
was left uncovered, \(W(A_s)-W(P_s)>\eta a_s\). For the next
retained index \(t>s\), we have \(A_t\subset P_s\). Consequently,
summing only over the retained indices \(s\ge5\),
\[
 \eta\sum_s a_s\le \sum_s\big(W(A_s)-W(P_s)\big)\le W(F).
\]
The path lemma bounds the entire cost, uniformly in the initial
segment. This proves \eqref{eq:ballwidth}.

Now let the \(T_i\) be finite and work in a common Euclidean space
containing their joint span. Additivity of support functions gives
\[
 \gamma_2\left(\sum_i\conv T_i\right)
 \lesssim W\left(\sum_i\conv T_i\right)
 =\sum_i W(T_i)\lesssim\sum_i\gamma_2(T_i)
\]
by Lemma~\ref{lem:directions}. For arbitrary \(T_i\), every finite
subset of the sum is contained in the sum of the hulls of finite
subsets of the \(T_i\). Apply \eqref{eq:finite}.
\end{proof}

Talagrand asks next for a geometric proof of the product inequality
\cite[Section 7, p.~18]{Status}. The argument below gives both
directions for arbitrary metric factors. We will use the upper bound
in Sections~\ref{sec:upper}--\ref{sec:failure}. For the upper bound
via product measures see \cite[Proposition 2.11.16 and Exercise 3.1.6]{Tal}.

\begin{theorem}\label{thm:product}
Let \((S_i,d_i)\), \(1\le i\le m\), be nonempty metric spaces.
On \(S=\prod_i S_i\) take \(d(x,y)^2=\sum_i d_i(x_i,y_i)^2\).
Then, with absolute constants,
\[
 \gamma_2(S,d)\asymp\sum_i\gamma_2(S_i,d_i).
\]
\end{theorem}

For finite Euclidean factors, place the factors in mutually orthogonal
subspaces. The product is then their Minkowski sum. Apply
\eqref{eq:ballwidth} and Lemma~\ref{lem:directions} in the common
ambient space to obtain
\[
 \gamma_2(S)\asymp W(S)=\sum_i W(S_i)\asymp\sum_i\gamma_2(S_i).
\]

For general factors we give two comparisons with ultrametrics. Recall
that a finite ultrametric is represented by a rooted tree with
nonincreasing heights along paths, zero at the leaves. The distance
between two leaves is the height at their last common ancestor.
This is a Euclidean metric. Give each edge from height \(a\) to
height \(b\) a separate orthogonal coordinate of length
\(\sqrt{(a^2-b^2)/2}\) and sum along each root-to-leaf path.

The upper comparison is immediate. On a finite metric space take
an admissible sequence of finite cost and use the diameters of its
cells as heights, stopping at singletons. The resulting ultrametric
dominates the given metric and preserves the diameter of every cell
of this sequence. Thus the Euclidean upper estimate applied to these
trees gives the desired upper bound on taking infima. In particular
this argument constructs the required partitions.

For the lower comparison we need the part of Talagrand's ultrametric
selection argument \cite{T87} discussed by Mendel and Naor
\cite[Section 1.1.1]{MN}. We give the argument since its tree will
also serve a different purpose in Section~\ref{sec:upper}.
We use the growth method of \cite[Section 2.9]{Tal}. For a related
formulation in terms of packing trees see \cite[Definition 1.3]{BDOS}.

For a nonempty subset $A$ of a finite metric space, consider finite rooted trees
with leaves in $A$ and centers in the ambient space. Each internal node $v$ has $b_v=2^{2^{n_v}}$
children, where $n_v$ is a nonnegative integer. For some $a_v>0$,
the leaves below the respective children lie in balls of radius
$a_v/16$ with centers at pairwise distance at least $a_v$.
There is no restriction on the order of the integers $n_v$. Starting
at the root, choose a child uniformly at each step, and denote by
$\pi$ the internal nodes visited. Put
\[
    F(A)=\sup\E\sum_{v\in\pi}a_v\sqrt{\log b_v},
\]
where the supremum runs over these trees, including a single leaf.
Two leaves that separate at $v$ are at distance at least $7a_v/8$.
If $w$ is an internal child of $v$, it follows that $a_w\le a_v/7$.
Thus $F(A)$ is finite. A tree on two diametral points gives
$F(A)\ge\diam A$.

\begin{lemma}\label{lem:score}
For every such $A$,
$\gamma_2(A)\lesssim F(A)$.
\end{lemma}

\begin{proof}
At step $n\ge0$, let $U$ be a cell of diameter $D>0$. Choose up to
$2^{2^n}$ points $x_j$ successively, each time maximizing
$F(U\cap B(x,D/128))$ among the points still available. Remove the
points still available in $B(x_j,D/8)$. The sets removed and
the remainder, if nonempty, are the new cells. Leave singletons
unchanged. Starting with $A$, the partition after $n$ steps has at most
$\prod_{j<n}(1+2^{2^j})\le 2^{2^{n+1}}$ cells. Repeating the initial
partition once makes the sequence admissible.

The removed cells have diameter at most $D/4$. If $x$ is in the
remainder, we have chosen all $2^{2^n}$ centers. Graft trees on the
sets $U\cap B(x_j,D/128)$ to a common root with $a=D/8$.
The choice of the centers gives
\[
 F(U)-F(U\cap B(x,D/128))\ge 2^{n/2}D/8 .
\]
Along the path of $x$, apply the backward selection of
Lemma~\ref{lem:path} to the steps at which $x$ lies in the remainder,
with relative radius $1/128$. The differences on the retained steps
telescope, by monotonicity of $F$, and their sum is at most $F(A)$.
The lemma now gives the assertion.
\end{proof}

\begin{proof}[Conclusion of the proof of Theorem~\ref{thm:product}]
For a finite factor \(A\) with at least two points, take a tree whose
average is at least \(F(A)/2\). On its leaves put the ultrametric
\(\rho\) of heights \(a_v\). We have \(\rho\le(8/7)d_A\), where
\(d_A\) is the original metric. We claim that
\(\gamma_2(\mathrm{leaves},\rho)\gtrsim F(A)\).

Fix an admissible sequence on the leaves. For a given \(n\), keep
only the first node \(v\) on each path with \(n_v=n\), if present.
The sum of the terms of that label on the path is at most \(7/6\)
times its first term. Given that the path reaches such a first node,
a cell of \(\rho\)-diameter less than \(a_v\) meets at most one of its
children. At level \(s=\max\{n-1,0\}\) there are at most \(b_v/2\)
cells, using the one-cell rule when \(n=0\). Hence at least half of
the conditional mass lies in cells of diameter at least \(a_v\).
Averaging over these disjoint first occurrences and summing over \(n\)
proves the claim, since \(2^{n/2}\le\sqrt2\,2^{s/2}\) and each level
is used at most twice.

Apply the Euclidean lower estimate to the product of these leaf
spaces. Their product metric is bounded by \(8/7\) times the original
product metric on that subset. Lemma~\ref{lem:score} now gives the
lower estimate for finite factors. Singletons can be omitted.
Both directions extend by \eqref{eq:finite}, since every finite subset
of a product lies in a product of finite subsets.
\end{proof}

The following reduction will let us use the Hilbert inequality on
a family of vectors chosen separately for each input set. It is the
partition version of the logarithmically weighted representation in
Talagrand \cite[Proposition 2.11.6 and Theorem 2.11.9]{Tal}.

\begin{lemma}\label{lem:atoms}
Call a finite family of vectors \(v_i\in X\) with numbers \(L_i\ge1\)
admissible if
\begin{equation}\label{eq:atoms}
 \sum_i 2^{-L_i}\le1,\qquad \sqrt{L_i}\|v_i\|\le1 .
\end{equation}
For \(V=\{0\}\cup\{v_i\}\) one has \(\gamma_2(V)\lesssim1\).
Conversely, for every finite nonsingleton \(T\subset X\) there are
\(t_0\in T\) and such a family with
\[
 T-t_0\subset 4\gamma_2(T)\conv V.
\]
In particular \(\C_X\asymp\sup_V\gamma_2(\conv V)\).
\end{lemma}

\begin{proof}
Assign one label to each distinct nonzero vector. At level \(s\ge1\)
isolate the labels with \(L_i<2^{s-1}\). Group the others according
to \(2^j\le L_i<2^{j+1}\) for \(s-1\le j<2s\) and put the remaining
tail with zero. These partitions refine, and have at most
\(2^{2^{s-1}}+s+2\le2^{2^s}\) cells for \(s\ge2\), and at most
three cells for \(s=1\). The tail at level \(s\) contributes at most
\(2^{1-s/2}\). A label in group \(j\) pays at most \(2^{1+(s-j)/2}\)
until it is isolated, with \(s\le j+1\). Both sums are bounded.

For the converse take partitions of cost at most \(2\gamma_2(T)\)
and choose representatives, starting at \(t_0\).
For each nonzero increment \(\Delta_i\) at level \(s\ge1\), put
\(L_i=2^{s+1}\) and \(v_i=\Delta_i/(\sqrt{L_i}\|\Delta_i\|)\).
The sum of the weights \(2^{-L_i}\) is at most
\(\sum_{s\ge1}2^{-2^s}<1\). Along the path to \(t\), the coefficients
of these vectors sum to at most
\[
 \sum_{i\text{ on the path}}\sqrt{L_i}\|\Delta_i\|
 \le 2\sum_{s\ge0}2^{s/2}\diam\mathcal A_s(t)
 \le4\gamma_2(T).
\]
Adding the increments proves the inclusion. Monotonicity and
homogeneity give the last assertion.
\end{proof}

We record the precise relation with the question in
\cite[Problem 8.1]{T96}. A bound for all weighted sequences, or even
just finiteness for each sequence with a vanishing weight, suffices
to test stability.

\begin{corollary}\label{cor:weights}
For a Banach space \(X\), the following conditions are equivalent.
\begin{enumerate}
\item \(\C_X<\infty\).
\item The quantity \(\gamma_2(\conv\{\pm t_i:i\ge1\})\) is uniformly
bounded over all sequences satisfying \(\sqrt{\log(i+1)}\,\|t_i\|\le1\).
\item For every sequence satisfying
\(\sqrt{\log(i+1)}\,\|t_i\|\to0\), the convex hull of
\(\{\pm t_i:i\ge1\}\) has finite \(\gamma_2\).
\end{enumerate}
In a Hilbert space the bound in \textup{(ii)} is absolute.
\end{corollary}

\begin{proof}
For each sign of \(t_i/\sqrt3\) take \(L_i=3\log(i+1)\).
Since \(2\sum_{i\ge1}(i+1)^{-3}<1\), Lemma~\ref{lem:atoms}
and \eqref{eq:finite} give \textup{(i)}\(\Rightarrow\)\textup{(ii)}.
Rescaling gives \textup{(iii)}.

Suppose that \(\C_X=\infty\). For every \(j\ge1\) take a finite
family \((v_{ji},L_{ji})_i\) as in \eqref{eq:atoms} for which
the hull of zero and the \(v_{ji}\) has cost at least \(2^{2j}\).
List the vectors \(2^{-j}v_{ji}\) in increasing order of \(L_{ji}+j\).
The sum of \(2^{-L_{ji}-j}\) over all pairs is at most one, so the
\(k\)th vector \(t_k=2^{-j}v_{ji}\) satisfies
\[
 \log k\le L_{ji}+j,\qquad
 \sqrt{\log(k+1)}\,\|t_k\|\le 2^{-j}\sqrt{j+2}.
\]
Each family is finite, so the last bound tends to zero. Yet the
symmetric hull has cost at least \(2^j\) for every \(j\).
Finally, Theorem~\ref{thm:geometric} gives the assertion for Hilbert
spaces, providing the geometric proof in
\cite[Research Problem 2.11.8]{Tal}.
\end{proof}

\section{Multiscale lower bounds}\label{sec:lower}

In our construction in \cite[Theorem 1.1]{ZZ}, a vertex is chosen separately in
each of $r$ simplices. After convexification one can average different
numbers of vertices in different rows. This gives $r$ contributions
to the chaining sum, at the expense of $O(r^2)$ bits for a vertex.
We show that $O(r)$ bits suffice. The point is that the averages in
all the rows can be taken with respect to the same index.

We first record an elementary packing estimate. We write
$[b]=\{1,\ldots,b\}$ and denote Hamming distance by $\Delta$
throughout this section.

\begin{lemma}\label{lem:code}
For integers $k\ge1$ and $m\ge16$ there is a set of at least
$2^{km/8}$ words in $[2^m]^k$ with pairwise Hamming distances
greater than $3k/4$.
\end{lemma}

\begin{proof}
A ball of radius $3k/4$ contains at most
$2^k 2^{3km/4}$ words. Such balls about a maximal separated
set cover the space.
\end{proof}

Let $16\le m_1\le\cdots\le m_r$ be integers, $k_i=2^i$ and
$B_i=2^{m_i}$. For each $1\le i\le r$, $0\le j<k_i$ and
$b\in[B_i]$ choose a vector $z_{i,j,b}\in X$. Put
\begin{equation}\label{eq:syncT}
 T=\left\{\sum_{i=1}^r z_{i,g\bmod k_i,b_i}\,:
        0\le g<2^r,\ g\in\mathbb Z,\ b_i\in[B_i]\right\}.
\end{equation}
Here $g$ specifies one position in each row. The labels $b_i$
at these positions are arbitrary. For an array $w$ with rows
$w_i=(w_{ij})_{0\le j<k_i}\in[B_i]^{k_i}$, put
\begin{equation}\label{eq:syncF}
 F(w)=\sum_{i=1}^r\frac{1}{k_i}\sum_{j=0}^{k_i-1}z_{i,j,w_{ij}}.
\end{equation}
For a fixed $g$ use $b_i=w_{i,g\bmod k_i}$ in \eqref{eq:syncT}.
As $g$ runs from $0$ to $2^r-1$, each position in row $i$ occurs
exactly $2^r/k_i$ times, as illustrated in Figure~\ref{fig:rows}. Thus
\[
  \log |T|\le r+\sum_{i=1}^r m_i,
  \qquad F(w)\in\conv T\quad\text{for every }w.
\]
\begin{figure}[htb]
\centering
\begin{tikzpicture}[x=1.06cm,y=.62cm,font=\small]
 \foreach \g in {0,...,7}{
   \node at (\g,.90) {\(\g\)};
 }
 \node[anchor=east] at (-.72,.90) {\(g\)};
 \foreach \row/\per/\letter in {0/2/a,1/4/b,2/8/c}{
   \node[anchor=east] at (-.72,-\row) {\(k=\per\)};
   \foreach \g in {0,...,7}{
    \pgfmathtruncatemacro{\pos}{mod(\g,\per)}
    \ifnum\pos=1
     \fill[black!14] (\g-.49,-\row-.47) rectangle (\g+.49,-\row+.47);
    \fi
    \node at (\g,-\row) {\(\letter_{\pos}\)};
   }
   \pgfmathtruncatemacro{\timescount}{8/\per}
   \foreach \e in {1,...,\timescount}{
     \draw[black!70,line width=.45pt] (\e*\per-\per-.49,-\row+.46)
       rectangle (\e*\per-.51,-\row-.46);
   }
   \draw[->,thin] (7.65,-\row) -- (8.26,-\row);
   \node[anchor=west] at (8.36,-\row)
    {\(\frac{1}{\per}\sum_{j=0}^{\pgfmathtruncatemacro{\last}{\per-1}\last}\letter_j\)};
 }
\end{tikzpicture}
\caption{Three rows with a common index. Write \(a_j,b_j,c_j\) for the
vectors selected by the three words. Each column sums to a vertex.
The shaded entries show the repetitions of position \(1\). Averaging
the eight column sums gives all three prescribed row averages, although
there are \(2\cdot4\cdot8=64\) possible triples of positions.}
\label{fig:rows}
\end{figure}

The following version of the product argument in
\cite[Proposition~2.1]{ZZ} will also be used when the row lengths
and the sizes of the alphabets vary together.

\begin{lemma}\label{lem:sync}
Suppose $a_i\ge0$ and that, for every pair of arrays $w,w'$ and
every $i$,
\[
 \Delta(w_i,w'_i)>3k_i/4
 \quad\Longrightarrow\quad
 \|F(w)-F(w')\|\ge a_i/\sqrt{k_i}.
\]
Then $\gamma_2(\conv T)\gtrsim\sum_{i=1}^r a_i\sqrt{m_i}$.
\end{lemma}

\begin{proof}
Choose each row independently and uniformly from the code of
Lemma~\ref{lem:code}. Given any admissible sequence of partitions
of $\conv T$, consider the levels
\[
   s_i=\lfloor\log(k_i m_i)\rfloor-4.
\]
They are distinct and positive, with
$k_i m_i/32<2^{s_i}\le k_i m_i/16$.
In a cell at level $s_i$ of diameter less than $a_i/\sqrt{k_i}$,
at most one word can occur in row $i$. The probability that $F(w)$
belongs to any such cell is at most
\[
   2^{2^{s_i}}2^{-k_i m_i/8}\le 2^{-k_i m_i/16}.
\]
The sum of these bounds is at most $\sum_{i\ge1}2^{-2^i}<1$.
At some point all the indicated diameters are therefore at least
$a_i/\sqrt{k_i}$. Summing the corresponding terms of the chain
proves the assertion.
\end{proof}

\needspace{13\baselineskip}
Recall that $\delta_p=1/2-1/p$, with $1/\infty=0$.
The estimates below are uniform in $p$.

\begin{theorem}\label{thm:lower}
For $2\le p\le\infty$, $d\ge1$ and $N\ge2$,
\begin{equation}\label{eq:lowerp}
   \EE_{\ell_p^d}(N)\gtrsim
      \bigl(\log\min\{2d,N\}\bigr)^{\delta_p} .
\end{equation}
For every infinite-dimensional Banach space $X$,
\begin{equation}\label{eq:lowerX}
   \EE_X(N)\gtrsim (\log N)^{\delta_{q_X}}.
\end{equation}
Both lower estimates hold for $\C_X(N)$ in the respective spaces.
\end{theorem}

\begin{proof}
Take $m_i=16$, $D=2^{r+16}$ and work first in
$Y=\ell_p^r(\ell_2^D)$. In row $i$ take $k_i2^{16}$ different
coordinate vectors $e_{i,j,b}$, and set
$z_{i,j,b}=r^{-1/p}e_{i,j,b}$. Every point of $T$ has norm one
and $\log |T|\le17r$. The norm of the difference of the $i$th
components in \eqref{eq:syncF} is
\[
  \frac{r^{-1/p}}{k_i}\sqrt{2\Delta(w_i,w'_i)}.
\]
Consequently
\begin{equation}\label{eq:rowlower}
 \gamma_2(T)\lesssim\sqrt r,
 \qquad \gamma_2(\conv T)\gtrsim r^{1-1/p}.
\end{equation}
In particular $\EE_Y(2^{17r})\gtrsim r^{\delta_p}$.
The reverse bound for $\C_Y$ follows from
Theorem~\ref{thm:geometric} by replacing the outer $\ell_p$ norm
by the $\ell_2$ norm, at cost $r^{\delta_p}$.

To pass to $\ell_p^{rD}$ let $W$ be an orthogonal Walsh matrix of
order $D$, with entries $\pm D^{-1/2}$. The map
$U=D^{\delta_p}W$ satisfies
\[
  \|Uu\|_p\ge\|u\|_2,
  \qquad \|Ue_j\|_p=1.
\]
Applying $U$ in each row preserves the norms of the vertices
and cannot decrease any distance in the hull. This gives
$\EE_{\ell_p^d}(N)\gtrsim r^{\delta_p}$ whenever
$d\ge rD$ and $N\ge2^{17r}$. Since $rD\le2^{18r}$, one may take
$r=\lfloor(\log\min\{d,N\})/18\rfloor$ whenever this is positive.
A two-point set takes care of the remaining cases.

By the Maurey--Pisier theorem \cite[Remark 0.2 and Theorems 1.1 and 2.3]{MP}, $\ell_{q_X}^n$ is
finitely representable in $X$ for every $n$, including the case
$q_X=\infty$ (see also \cite[Theorem 1]{BU}). A linear embedding of distortion
at most two loses at most a factor two in the ratio defining
$\EE$. This proves \eqref{eq:lowerX}. The last assertion follows
from $\gamma_2(T)\lesssim\diam(T)\sqrt{\log|T|}$.
\end{proof}

The estimate in \cite[Corollary~1.2]{ZZ} gives the exponent
$\delta_{q_X}/2$ in \eqref{eq:lowerX}. The change of exponent
comes entirely from the choice of vertices. In \eqref{eq:syncT}
the positions in the rows are determined by $r$ bits, whereas
choosing these positions independently would cost
$\sum_{i=1}^r i$ bits. The row averages in \eqref{eq:syncF} are
the same in either case.

A further consequence concerns the distinction between the cost of
a single covering and that of a chain. For a precompact set $A$ let
$N(A,t)$ be its covering number by ambient balls of radius $t$ and put
\[
  e_n(A)=\inf\{t>0:N(A,t)\le2^{n-1}\},
  \qquad J(A)=\int_0^\infty\sqrt{\log N(A,t)}\,dt .
\]
For entropy numbers of convex hulls see Carl, Kyrezi and Pajor
\cite{CKP}. Chang \cite{Chang} also considered comparing the covering
numbers of a set and its hull in connection with Problem~7.1. Talagrand
\cite[Lemmas 7.5 and 7.6]{T96} obtained the corresponding weighted
covering bound in the $2$-smooth setting by the empirical method.
We give the covering estimate we need, since the same choice of
probabilities will be useful in the next section.

\begin{lemma}\label{lem:entropy}
If $X$ has type $2$, then for every precompact $A\subset X$,
\[
 \sup_{n\ge1}\sqrt n\,e_n(\overline{\conv} A)
      \lesssim T_2(X)\gamma_2(A).
\]
\end{lemma}

\begin{proof}
Suppose first that $A$ is finite. By Lemma~\ref{lem:atoms} it
suffices to cover $K=\conv(\{0\}\cup\{v_i\})$, where the finite family is indexed by positive integers,
$L_i\ge1$, $\sum_i 2^{-L_i}\le1$ and $\|v_i\|\le L_i^{-1/2}$.
For $x=\sum_i\lambda_i v_i$ with $\lambda_i\ge0$ and
$\sum_i\lambda_i\le1$, choose an index $I$ and a vector $Y$ by
\begin{equation}\label{eq:sample}
  \Pp\{I=i\}=\lambda_i/L_i\quad(i\ne0),\qquad
  Y=L_Iv_I,
\end{equation}
assigning the remaining probability to $I=0$ with $L_0=0$, $v_0=0$.
Then $\E Y=x$, $\E\|Y\|^2\le1$ and $\E L_I\le1$. By symmetrization
and type $2$, the mean of $k$ independent copies satisfies
\[
  \E\left\|k^{-1}\sum_{j=1}^kY_j-x\right\|
    \le \frac2k\E\left\|\sum_{j=1}^k\varepsilon_jY_j\right\|
    \le 2T_2(X)/\sqrt k ,
\]
where the signs are independent of the copies. Hence some realization
has error at most $8T_2(X)/\sqrt k$ and $\sum_jL_{I_j}\le4k$.
The number of possible index sequences of this cost is at most
\[
  2^{4k}\left(1+\sum_{i\ne0}2^{-L_i}\right)^k\le2^{5k}.
\]
This proves the estimate at $n=5k+1$ and hence for every $n$,
using the diameter bound for $n\le5$.

Every finite subset of $\conv A$ is contained in the convex hull
of a finite subset of $A$. The corresponding covering bound at
radius $t$ rules out more than $2^{n-1}$ points at mutual distances
greater than $2t$. A maximal such packing covers $\conv A$ by
closed balls of radius $2t$, and these also cover its closure.
\end{proof}

\begin{theorem}\label{thm:compact}
Suppose $X$ has type $2$ and $\sup_N\EE_X(N)=\infty$. There is
a compact symmetric set $A=\{0\}\cup\{\pm t_i:i\ge1\}$ in $X$
with $\sqrt{\log(i+1)}\,\|t_i\|\to0$ such that, for
$K=\overline{\conv} A$,
\[
 J(A)<\infty,\qquad
 \lim_{n\to\infty}\sqrt n\,e_n(K)=0,\qquad
 \gamma_2(K)=\infty .
\]
In particular, this holds in $\ell_p$ for every $2<p<\infty$.
\end{theorem}

\begin{proof}
After translation and dilation, choose finite $T_j$ in the unit ball
with $|T_j|\ge2$ and
$\gamma_2(\conv T_j)\ge 2^{2j}\sqrt{\log |T_j|}$.
Set $b_j=2^{-j}/\sqrt{\log |T_j|}$ and
\[
 A_l=\{0\}\cup\bigcup_{j\ge l} b_j(T_j\cup(-T_j)),\qquad A=A_1 .
\]
These sets are compact since $b_j\to0$. List the points of $b_jT_j$
over all $j$ in increasing order of $j+\log|T_j|$. The sum of the
weights $2^{-j}/|T_j|$ over these labels is one. Thus for the $i$th
term, belonging to group $j$, we have
\[
 \sqrt{\log(i+1)}\,\|t_i\|\le b_j\sqrt{j+1+\log|T_j|}
 \le 2^{-j}\sqrt{j+2}\longrightarrow0.
\]
To cover $A_l$ at radius
$t$, use the ball about zero and all points in the groups with
$b_j>t$. Thus $N(A_l,t)\le\prod_{j\ge l:\,b_j>t}(1+2|T_j|)$ and
\[
   \gamma_2(A_l)\lesssim J(A_l)
      \le \sum_{j\ge l} b_j\sqrt{\log(1+2|T_j|)}
      \lesssim 2^{-l}
\]
by Dudley's entropy bound \cite{Dudley,Tal}. On the other hand,
$\gamma_2(K)\ge b_j\gamma_2(\conv T_j)\ge2^j$ for every $j$.

Let $P_l$ be the convex hull of zero and the first $l-1$ groups.
Then $K\subset P_l+\overline{\conv} A_l$. Multiplying covers and
applying Lemma~\ref{lem:entropy} gives
\[
   e_{2n-1}(K)\le e_n(P_l)+C T_2(X)2^{-l}/\sqrt n .
\]
For fixed $l$, the first term decays exponentially in $n$ by finite
dimensionality. Letting first $n$ and then $l$ tend to infinity
proves the limit, by monotonicity of $e_n$. The last assertion now
follows from Theorem~\ref{thm:lower}.
\end{proof}

For \(2<p<\infty\), the failure of the uniform bound in
\cite[Problem 8.1]{T96} already follows from \cite{ZZ} by rescaling
finite sets. Theorem~\ref{thm:compact} gives a single sequence in
\(\ell_p\) with a stronger decay condition. Even the entropy numbers
of its closed symmetric hull are \(o(n^{-1/2})\). The obstruction is
in the sum over scales.

\section{Upper bounds and layered representations}\label{sec:upper}

The sampling argument of Lemma~\ref{lem:entropy} has a second use. Represent a
point of the hull as the mean of a random rescaled atom. If the
point belongs to one of several well-separated sets, a few independent
samples suffice to identify the set. This gives a lower bound on
the information about the atom revealed by each split of a tree.
In the geometric proof of Section~\ref{sec:geom} the loss of support
controlled a term of the chaining sum. Here the loss of entropy
controls its square. We first estimate the sum of these squares.

\begin{theorem}\label{thm:dimension}
If $Y$ is a Banach space of dimension $d\ge1$, then
\[
   \C_Y\lesssim T_2(Y)\sqrt{\log(2d)}.
\]
\end{theorem}

We use the trees of Lemma~\ref{lem:score}. Averaging branch sums under
uniform choices of children is useful here because the conditional
entropies telescope. For another use of statistical testing in majorizing
measure estimates see Pathak and Zhivotovskiy \cite{PZ}. In our setting
the observations are samples from a representation of a barycenter.

\begin{proof}[Proof of Theorem~\ref{thm:dimension}]
By Lemma~\ref{lem:atoms} it suffices to consider
$K=\conv(\{0\}\cup\{v_i\})$ with $L_i\ge1$,
$\sum_i2^{-L_i}\le1$ and $\sqrt{L_i}\|v_i\|\le1$.
Write $T=T_2(Y)$. Take a tree on a finite subset of $K$ and let $Z$
be the random leaf. Given $Z=z$, write $z=\sum_i\lambda_i v_i$ with
$\lambda_i\ge0$ and $\sum_i\lambda_i\le1$. Choose a label $I=i$ with
probability $\lambda_i/L_i$, assigning the remaining mass to $I=0$.
Let $W_i=L_i v_i$ and $W_0=0$. Then
\[
    \E(W_I\mid Z)=Z,\qquad
    \E(\|W_I\|^2\mid Z)\le1,\qquad
    H(I)\le2 ,
\]
where $H(P)=-\sum_i P(i)\log P(i)$ and $H(I)$ denotes the entropy of
the law of $I$. Indeed, setting $L_0=0$, the lengths
$1+L_i$ including the zero label satisfy Kraft's inequality. Thus
$H(I)\le 1+\E L_I\le2$ by concavity of the logarithm.

At a node $v$ let $P_v$ be the conditional law of $I$ given that the
path visits $v$. For an internal node put $a=a_v$, $b=b_v$, and write
$P_1,\ldots,P_b$ for the laws at its children. We claim that
\begin{equation}\label{eq:information}
   a^2\log b\lesssim T^2
   \left(H(P_v)-\frac1b\sum_{j=1}^b H(P_j)\right).
\end{equation}
The mean $\mu_j$ of $W_I$ under $P_j$ lies in the ball of the $j$th
child. Hence the means are at least $7a/8$ apart. Choose $J$ uniformly
in $\{1,\ldots,b\}$ and, conditionally on $J=j$, draw $k$ independent
labels $I_1,\ldots,I_k$ from $P_j$. By symmetrization and type $2$,
under this conditional law,
\[
  \E\left\|\frac1k\sum_{l=1}^k W_{I_l}-\mu_j\right\|
  \le \frac2k\E\left\|\sum_{l=1}^k\varepsilon_l W_{I_l}\right\|
  \le \frac{2T}{\sqrt k}.
\]
For $k=\lceil(64T/a)^2\rceil$, the nearest mean to the empirical
average therefore identifies $J$ with probability of error at most
$1/8$. Write $V=(I_1,\ldots,I_k)$. Fano's inequality \cite{CT}, obtained by conditioning on whether an error
occurred, gives
$H(J\mid V)\le h_2(1/8)+\frac18\log b$, where $h_2$ denotes binary
entropy. Since $b\ge2$, the information revealed about $J$ satisfies
\[
   \begin{aligned}
   \tfrac14\log b&\le H(J)-H(J\mid V)= H(V)-H(V\mid J)\\
   &\le k\left(H(P_v)-\frac1b\sum_jH(P_j)\right).
   \end{aligned}
\]
Here each label has marginal law $P_v$ and the labels are independent
conditionally on $J$. As $7a/8\le\diam K\le2$ and $T\ge1$, this proves
\eqref{eq:information}.

Averaging down the tree makes the entropy differences telescope. Thus
\[
     \E\sum_{v\in\pi} a_v^2\log b_v\lesssim T^2 H(I)\lesssim T^2 .
\]
At any internal child $w$ of $v$ we have
$7a_w/8\le a_v/8$. Consequently each path has only $O(\log(2d))$
nodes with $a_v\ge d^{-1/2}$. Their expected contribution to the score
is at most $CT\sqrt{\log(2d)}$ by Cauchy--Schwarz.

For the smaller scales, packing the means in the unit ball of $Y$
gives $b_v\le(1+16/(7a_v))^d$. Along a path the successive scales
below $d^{-1/2}$ are at most $7^{-l}d^{-1/2}$, $l\ge0$. Since
$t\sqrt{\log(1+3/t)}$ is increasing, the remaining score is at most
\[
   \sum_{l\ge0}7^{-l}\sqrt{\log(1+3\cdot7^l\sqrt d)}
     \lesssim\sqrt{\log(2d)} .
\]
Lemma~\ref{lem:score} and finite determination of $\gamma_2$ finish
the proof.
\end{proof}

For fixed $2<p<\infty$, Theorem~\ref{thm:dimension} gives the same power of
$\log d$ for all $\ell_p^d$. To see how the power depends on $p$,
we separate the coordinates of each atom according to size. On a
single level the Euclidean norm can be used after a change of scale.
What matters is how to put the levels back together when the atoms
are averaged.

\begin{lemma}\label{lem:layers}
Let $2<p<u<\infty$, and set
\[
  \delta_p=\frac12-\frac1p,\quad h=\frac{2}{p-2},\quad
  s=h(1-p/u),\quad J=\lceil\delta_p\log d\rceil,\quad m=d(J+1).
\]
There are maps $A\colon\ell_p^d\to\ell_2^m$ and
$B\colon\ell_p^d\to\ell_u^m$ with
$\|Ax\|_2\le\sqrt5\|x\|_p$ and $\|Bx\|_u\le\|x\|_p$ such that
for all finite families $x_i$, real scalars $c_i$ and $R>0$,
\begin{equation}\label{eq:layer-bound}
  \left\|\sum_i c_i x_i\right\|_p
  \le C_s\left(
  R\left\|\sum_i c_i Ax_i\right\|_2+
  R^{-s}\left\|\sum_i c_i Bx_i\right\|_u\right).
\end{equation}
One may take $C_s=2+(1-2^{-s})^{-1}$.
\end{lemma}

\begin{proof}
For $x\ne0$ put $t_j=|x_j|/\|x\|_p$. The factor that converts the
quadratic mass $t_j^2$ into $t_j^p$ is the square of
$t_j^{(p-2)/2}$. Group coordinates for which this last quantity is
between two consecutive powers of $2$. More precisely, put $x_j$ in
position $(j,k)$ of an otherwise zero array $y(x)$ if
\[
  2^{-h(k+1)}<t_j\le2^{-hk},\quad 0\le k<J,
  \qquad\text{or if}\qquad
  t_j\le 2^{-hJ},\quad k=J .
\]
Set $y(0)=0$ and define
\[
     (Ax)_{jk}=2^{-k}y_{jk}(x),\qquad
     (Bx)_{jk}=2^{sk}y_{jk}(x).
\]
For $k<J$ the assigned coordinates satisfy
$2^{-2k}t_j^2\le4t_j^p$. On the last level their total quadratic
mass after weighting is at most $d\,2^{-2(1+h)J}\le1$.
Also $2^{usk}t_j^u\le t_j^p$ on every level since $us=h(u-p)$.
These are the asserted norm bounds.

Now form $z=\sum_i c_i y(x_i)$ and put
\[
    a_j=\left(\sum_k2^{-2k}|z_{jk}|^2\right)^{1/2},\qquad
    b_j=\left(\sum_k2^{usk}|z_{jk}|^u\right)^{1/u}.
\]
With $\theta=1/(1+s)$ we have
\[
 \left|\sum_i c_i x_{i,j}\right|
 \le\sum_k\min\{2^k a_j,2^{-sk}b_j\}
 \le\left(2+\frac{1}{1-2^{-s}}\right)a_j^{1-\theta}b_j^\theta .
\]
Indeed, split the geometric sums where the two bounds cross. As
$1/p=(1-\theta)/2+\theta/u$, H\"older's inequality gives the bound
$C_s\|a\|_2^{1-\theta}\|b\|_u^\theta$. Replacing the factors by
$R\|a\|_2$ and $R^{-s}\|b\|_u$ leaves the product unchanged.
The arithmetic-geometric mean inequality proves \eqref{eq:layer-bound}.
\end{proof}

The level of a coordinate depends on the atom. Hence the same
coordinate in two atoms may enter the sum on different levels.
Inequality \eqref{eq:layer-bound} allows us to assign the levels
\emph{before} taking convex combinations. To see the choice of scales, take an integer $k\ge0$
such that $n=2^{hpk}$ is an integer at most $d$ (for example,
$p=4$ and $n=16^k$). An $\ell_p$-unit vector constant on a support
of size $n$ has nonzero entries of modulus $2^{-hk}$. Its Euclidean norm
is $2^k$, while its $\ell_u$ norm is $2^{-sk}$. The two multipliers
in the construction normalize precisely these two norms.

We explain how to pass from such estimates to convex hulls. The
product inequality is useful precisely because it has a constant
independent of the number of factors.

\begin{lemma}\label{lem:transfer}
Let \(U_j:X\to Y_j\), \(1\le j\le m\), be maps between normed spaces
with \(\|U_jx\|\le\|x\|\). Suppose that for all finite families
\(v_i\in X\) and scalars \(c_i\),
\[
 \left\|\sum_i c_i v_i\right\|^2
 \le\sum_{j=1}^m D_j^2\left\|\sum_i c_i U_j v_i\right\|^2 .
\]
Then \(\C_X\lesssim\sum_{j=1}^m D_j\C_{Y_j}\) for \(D_j>0\).
\end{lemma}

\begin{proof}
Take a family as in \eqref{eq:atoms}. For each point \(x\) of its
hull with zero, choose one representation
\(x=\sum_i\lambda_i(x)v_i\) with nonnegative coefficients summing
to at most one. The map
\[
 x\longmapsto
 \left(D_j\sum_i\lambda_i(x)U_jv_i\right)_{j=1}^m
\]
does not decrease distances in the \(\ell_2\) product metric. Its
range lies in the product of the hulls of zero and the \(D_j U_jv_i\).
The cost of the \(j\)th hull is at most \(CD_j\C_{Y_j}\) by
Lemma~\ref{lem:atoms}. Apply Theorem~\ref{thm:product} and use
Lemma~\ref{lem:atoms} once more.
\end{proof}

All applications to countable sums below can first be made on finite
partial sums. In fact, the convexification constant of an
\(\ell_2\)-sum is the supremum over these partial sums. For a finite
set \(T\), projections onto increasing partial sums converge to the
identity uniformly on the unit sphere of \(\operatorname{span}T\).
Their restrictions to that span thus have distortion tending to one,
and they commute with convexification.

\begin{theorem}\label{thm:finite}
For $2<p<\infty$, write $L(t)=\log(2t)\log\log(4t)$. Then
\[
   (\log(2d))^{\delta_p}\lesssim_p \C_{\ell_p^d}
       \lesssim_p L(d)^{\delta_p}.
\]
For every $L_p$ space and $N\ge2$ we have
$\C_{L_p}(N)\lesssim_p L(N)^{\delta_p}$. For $\ell_p$ the lower bound
is $\C_{\ell_p}(N)\gtrsim_p (\log N)^{\delta_p}$.
\end{theorem}

\begin{proof}
For $u\ge2$ one has $T_2(\ell_u^m)\lesssim\sqrt u$ uniformly in $m$.
Indeed, expansion at the next even integer $2l\ge u$ bounds the
scalar Rademacher $L_u$ norm by $\sqrt{2l}$ times the Euclidean norm
of the coefficients. Sum the $u$th powers over coordinates and apply
the triangle inequality in $\ell_{u/2}$.

Apply Lemma~\ref{lem:transfer} to \(A/\sqrt5\) and \(B\) in
Lemma~\ref{lem:layers}. We may square \eqref{eq:layer-bound} at
a cost of two on the right. For \(u\ge2p\) we have \(s\ge1/(p-2)\).
Thus Theorems~\ref{thm:geometric} and~\ref{thm:dimension} give
\[
 \C_{\ell_p^d}\lesssim_p R+R^{-s}\sqrt{u\log(2m)}.
\]
Choose
\[
 u=2p+\log\log(4d),\qquad
 R=(u\log(2m))^{1/(2(1+s))}.
\]
Since $1/(2(1+s))=\delta_p/(1-2/u)$ and
$\log(2m)\lesssim\log(2d)$, this gives $R\lesssim_p L(d)^{\delta_p}$.
Indeed, the excess in the exponent is $2\delta_p/(u-2)$ and
$\log L(d)\lesssim u-2$.
This proves the first upper bound.

To pass to $N$ points, we record a simple discretization. Let $V$ be
an $n$-dimensional subspace of $L_p(\mu)$. Choose an Auerbach basis
$f_1,\ldots,f_n$ in $V$ and set $\rho=n^{-1}\sum_i|f_i|^p$.
For $\|f\|_p=1$ all its coefficients have modulus at most one.
Under the probability measure $\rho\,d\mu$, the variable
$|f|^p/\rho$ lies in $[0,n^p]$ and has mean one. For
$M=\lceil C n^{2p+1}\rceil$ independent samples the empirical mean
differs from one by more than $1/4$ with probability at most
$2\exp(-M/(32n^{2p}))$ by Hoeffding's inequality \cite{Hoeffding}. Thus we may choose a
sample for which every member of a $1/8$-net of the unit sphere of
cardinality at most $17^n$ satisfies the desired estimate.
Evaluation at these points, weighted by $(M\rho)^{-1/p}$, defines a
linear map into $\ell_p^M$, using fixed representatives of the basis
functions. Its norm is at most $(5/4)^{1/p}/(1-1/8)$ and its lower
bound on the unit sphere is at least $(3/4)^{1/p}$ minus one eighth
of this norm. Its distortion is therefore at most two.
Apply this to the span of the given points and use $L(M)\lesssim_p L(N)$.

For the lower bounds use the sets in Theorem~\ref{thm:lower}. Both
their cardinalities and their ambient dimensions are at most $2^{Cr}$
for $r$ rows. Taking $r$ comparable to $\log d$ or $\log N$, respectively,
gives the assertion. Bounded values of $d$ and $N$ follow by taking
two points.
\end{proof}

At the endpoint $p=\infty$ a further factor of order
$\sqrt{\log d}$ appears compared with the power suggested by
$\delta_p$. We obtain this factor simultaneously in many rows
by using sign vectors in place of the coordinate vectors.

\begin{theorem}\label{thm:infty}
For every $d\ge1$, $\C_{\ell_\infty^d}\asymp\log(2d)$.
\end{theorem}

\begin{proof}
The upper bound follows from Theorem~\ref{thm:dimension} since
$\ell_\infty^d$ is within distortion two of $\ell_u^d$ for
$u=\max\{2,\log d\}$.

Fix $r\ge8$ and $D=2^{16r}$. Use Lemma~\ref{lem:sync} with $r$ rows,
$m_i=16$ and $k_i=2^i$. In each row $i>r/2$, choose the
$z_{i,j,b}$ independently and uniformly in $\{-1,1\}^D$, using
disjoint blocks of coordinates in $\ell_\infty^{rD}$. Set the
vectors in the first $\lfloor r/2\rfloor$ rows equal to zero.

For two words in row $i>r/2$ differing in $l>3k_i/4$ places, a
coordinate of the difference of their row averages is distributed
as $k_i^{-1}$ times a sum of $2l$ independent signs. Divide the signs
into $r$ groups, each of size at least $k_i/(2r)$. For a sum $S$ of
$q$ independent signs, $\E S^2=q$ and $\E S^4\le3q^2$. Applying
Paley--Zygmund to $S^2$ and using symmetry gives
$\Pp\{S\ge\sqrt{q/2}\}\ge1/24$.
Thus the coordinate is at least $\frac12\sqrt{r/k_i}$ with
probability at least $24^{-r}$. By independence across coordinates,
the probability that some such pair fails to attain this distance
in the supremum norm is at most
\[
     r\,2^{32\cdot2^r}\exp(-D\,24^{-r})<1.
\]
Fix a successful choice. The vertices have norm at most one and
$\log |T|\le17r$, so $\gamma_2(T)\lesssim\sqrt r$.
Lemma~\ref{lem:sync} gives $\gamma_2(\conv T)\gtrsim r^{3/2}$.
Since $\log(rD)\asymp r$, monotonicity in $d$ gives the lower bound
for all sufficiently large $d$. Two points suffice in the remaining
dimensions.
\end{proof}

The distinction between dimension and cardinality is particularly
pronounced here. With only the number of vertices prescribed, one
can place an entire simplex in a much larger space.

\begin{proposition}\label{prop:worst}
For every Banach space \(X\) and \(N\ge2\),
\[
 \C_X(N)\lesssim\sqrt{N/\log N}.
\]
If \(X\) has no finite cotype, then
\(\EE_X(N)\asymp\C_X(N)\asymp\sqrt{N/\log N}\).
\end{proposition}

\begin{proof}
In Lemma~\ref{lem:atoms}, keep the parent representative in the child
containing it. Every nonzero increment then introduces a new
representative, so there are at most \(N-1\) atoms for \(|T|\le N\).
Split them at \(L_i=\tfrac12\log N\) and include zero in each of the
two hulls. At most \(\sqrt N\) indices satisfy \(L_i<\tfrac12\log N\)
by \eqref{eq:atoms}. Their hull has radius at most one, and the other
hull has radius at most \(\sqrt{2/\log N}\).
A ball of radius \(t\) in dimension \(n\) has \(\gamma_2\lesssim t\sqrt n\),
by the covering bound \((1+2t/u)^n\) at radius \(u\) and Dudley's
integral. The original hull of atoms lies in the sum of the two hulls.
Addition is \(\sqrt2\)-Lipschitz on the \(\ell_2\) product. Hence
Theorem~\ref{thm:product} bounds the cost by
\(C(N^{1/4}+\sqrt{N/\log N})\). The inclusion in
Lemma~\ref{lem:atoms} proves the upper bound.

For the converse take \(k=\lfloor N/2^{16}\rfloor\), initially
\(N\ge2^{16}\), and the coordinate vectors of \(\ell_1^{k2^{16}}\),
arranged in \(k\) rows of length \(2^{16}\). Average one vector per row
according to each word of Lemma~\ref{lem:code} with \(m=16\).
The averages for distinct words have distance greater than \(3/2\).
At level \(\lfloor\log k\rfloor\) there are at most \(2^k\) cells
and at least \(2^{2k}\) words. This gives a lower bound \(c\sqrt k\)
for the hull.
The map \(x\mapsto(\sum_j\sigma_jx_j)_{\sigma\in\{-1,1\}^{k2^{16}}}\)
embeds this \(\ell_1\) space isometrically into a finite-dimensional
\(\ell_\infty\) space. Transfer the example to \(X\) as in
Theorem~\ref{thm:lower}. This gives the lower bound for \(\EE_X(N)\).
The bounded range of smaller \(N\) follows from two points.
\end{proof}

\section{Convex-hull stability in direct sums}\label{sec:blocks}

Consider a finite or countable Hilbertian sum
\[
 X=\left(\bigoplus_{j\in I}\ell_{p_j}^{d_j}\right)_2,
 \qquad 2\le p_j\le\infty,\qquad d_j\ge1 .
\]
Write \(\eta_j=1/2-1/p_j\) in this section. A large block gives a
lower bound by Theorem~\ref{thm:lower}. There is another way for the same
construction to occur. One can write the rows of a matrix across many
blocks, using a single column in each block. Thus the relevant question is how many blocks can accommodate
the same number of rows.

For every integer \(r\ge2\) set
\[
 \beta(r)=\sup\left\{\min_{j\in J}\eta_j:
    J\subset I,\ |J|=2^r,\ d_j\ge r\ \text{for all } j\in J\right\},
\]
where the supremum of the empty family is zero. Define
\begin{equation}\label{eq:K}
 K=\max\left\{2,\ \sup_{j\in I}(\log(2d_j))^{\eta_j},\
                       \sup_{r\ge2}r^{\beta(r)}\right\}.
\end{equation}

\begin{theorem}\label{thm:blocks}
For the space \(X\) above,
\begin{equation}\label{eq:block}
 K\lesssim\EE_X\lesssim\C_X\lesssim K^2 .
\end{equation}
In particular, on this class of spaces either convex-hull inequality
holds with a space-dependent constant if and only if \(K<\infty\). The exponent \(2\) in the upper bound cannot be decreased
uniformly over the class.
\end{theorem}

\begin{proof}
It remains to verify the lower bound involving \(\beta(r)\) and the upper
bound for \(\C_X\). For \(r<32\) the quantity
\(r^{\beta(r)}\) is bounded by an absolute constant. For \(r\ge32\),
consider any family of \(2^r\) blocks of dimension at least \(r\),
if such a family exists. Put \(t=r-16\),
\(D=2^r=2^{t+16}\), and let \(p_*\) be the least of their exponents.
Take the \(t\) rows in the proof of Theorem~\ref{thm:lower} with
\(p=p_*\). Apply the orthogonal Walsh matrix \(W\) of order \(D\) to
each row, and place the resulting columns in the first \(t\) coordinates
of the chosen blocks.

At a vertex, every entry now has modulus \(t^{-1/p_*}/\sqrt D\).
Column \(j\) therefore has \(\ell_{p_j}\) norm at most \(1/\sqrt D\),
and the vertex belongs to \(B_X\). On the other hand, projection onto
any one row has norm at most one from this matrix space into
\(\ell_2^D\). Since \(W\) preserves Euclidean distances, all the row
separations used in \eqref{eq:rowlower} survive. This gives
\(\EE_X\gtrsim t^{1/2-1/p_*}\asymp r^{1/2-1/p_*}\), as required.

For the upper bound suppose \(K<\infty\). By the observation
after Lemma~\ref{lem:transfer} we may restrict to finite partial sums,
using the same \(K\). We first explain how the two
terms in \eqref{eq:K} are used together. In any collection of blocks
with \(\eta_j\ge 1/\alpha\), \(\alpha\ge2\), put
\(r_\alpha=\lceil(2K)^\alpha\rceil\).
There are fewer than \(2^{r_\alpha}\) blocks in this collection
with \(d_j\ge r_\alpha\), since otherwise
\(K\ge r_\alpha^{1/\alpha}\ge2K\). Each satisfies
\(\log(2d_j)\le K^\alpha\). Thus the sum \(D_\alpha\) of the dimensions
of these large blocks satisfies
\begin{equation}\label{eq:groupcount}
 \log(2+D_\alpha)\lesssim (2K)^\alpha .
\end{equation}
The smaller blocks will be compared directly with Euclidean space.

Group the indices with \(p_j>2\) as follows, using the indicated value of
\(\alpha\) to distinguish large and small blocks within each group.
\[
\begin{array}{c@{\qquad}l@{\qquad}c}
 \text{group}&\text{range}&\alpha\\[2pt]\hline
 \vphantom{\Big|} * & K+6<p_j\le\infty & 2+4/(K+4)\\
 2 & 6<p_j\le K+6 & 3\\
 k\ge3 & k\le 1/\eta_j<k+1 & k+1 .
\end{array}
\]
Here \(1/\eta_j=2+4/(p_j-2)\) for finite \(p_j>2\).
In each group \(\alpha\eta_j\le3/2\). For a small block the map
\(x\mapsto d_j^{-\eta_j}x\) into Euclidean space is contractive and
its inverse has norm at most \(d_j^{\eta_j}\lesssim K^{3/2}\).
These maps and the identities on the Hilbert blocks combine into one
Hilbert space map.

Let \(Y_*\) and \(Y_2\) be the sums of the large blocks in the first two
groups. For a Hilbertian sum the type \(2\) constant is the supremum
of the type \(2\) constants of the summands, by summing squares.
Every \(\ell_p^d\), \(2\le p\le\infty\), has type \(2\) constant at most
\(C\sqrt{\log(2d)}\), by truncating \(p\) at \(\max\{2,\log d\}\)
at cost at most two. For \(Y_*\), \eqref{eq:groupcount} gives
\(\log(2+\dim Y_*)\lesssim K^2\), since
\((2K)^{4/(K+4)}\lesssim1\). For \(Y_2\) we have
\(\log(2+\dim Y_2)\lesssim K^3\) and \(T_2(Y_2)\lesssim\sqrt K\).
Consequently Theorem~\ref{thm:dimension} gives
\begin{equation}\label{eq:two-groups}
 \C_{Y_*},\ \C_{Y_2}\lesssim K^2 ,
\end{equation}
where empty groups are omitted here and below.

For the remaining large blocks \(2<p_j\le6\). Use
Lemma~\ref{lem:layers} with \(u=12\) and \(R=(8K)^2\).
The constants are uniform since the parameter \(s_j\) of that lemma
satisfies
\[
 s_j=\frac{2}{p_j-2}\left(1-\frac{p_j}{12}\right)
 \ge\frac{1}{4\eta_j}-\frac12\ge\frac{k-2}{4}.
\]
Combine all their \(A\)-coordinates with the preceding Hilbert space
map into a single map \(U\) taking values in a Hilbert space \(H\).
For each \(k\ge3\) combine the \(B\)-coordinates of the large blocks
of this group into a map \(V_k\) with values in
\[
 Y_k=\left(\bigoplus_j\ell_{12}^{m_j}\right)_2,\qquad
 m_j=d_j(1+\lceil\eta_j\log d_j\rceil),
\]
where the sum is over just these blocks. Since \(m_j\le 2d_j^2\),
\eqref{eq:groupcount} and Theorem~\ref{thm:dimension} imply
\begin{equation}\label{eq:costk}
 \C_{Y_k}\lesssim \sqrt{\log(2+\dim Y_k)}
                 \lesssim(2K)^{(k+1)/2}.
\end{equation}
Write \(V_*,V_2\) for the coordinate projections onto \(Y_*,Y_2\).
We have \(\|Ux\|\le\sqrt5\|x\|\) and \(\|V_i x\|\le\|x\|\) for
every index \(i\). Write \(S(V)=\sum_l c_l V(v_l)\) for a fixed finite
linear combination and let \(S=\sum_l c_l v_l\). Squaring
\eqref{eq:layer-bound} in each block and summing gives
\begin{equation}\label{eq:sumlift}
 \|S\|_X^2\lesssim R^2\|S(U)\|_H^2+
   \sum_{i\in\{*,2\}}\|S(V_i)\|_{Y_i}^2+
   \sum_{k\ge3}R^{-(k-2)/2}\|S(V_k)\|_{Y_k}^2 .
\end{equation}
The first term is a single Hilbert norm. This is essential since its
coefficient has no decay in \(k\). Applying Lemma~\ref{lem:transfer}
with \(U/\sqrt5\) and the \(V_i\), and using
\eqref{eq:two-groups} and \eqref{eq:costk}, we obtain
\[
 \C_X\lesssim R+K^2+
 \sum_{k\ge3}R^{-(k-2)/4}(2K)^{(k+1)/2}\lesssim K^2.
\]
Indeed the summands have ratio \(1/2\) and the first is \(O(K^{3/2})\).
For a single block \(\ell_\infty^d\), \(K\asymp\sqrt{\log(2d)}\)
whereas \(\C_X\asymp\log(2d)\) by Theorem~\ref{thm:infty}.
\end{proof}

\section{A stable space with unbounded Hilbert distortion}\label{sec:failure}

We return to Problem 7.2 of \cite{Status}. We first give a direct
estimate for the distortion of a possibly nonlinear embedding.
For a normed space \(Z\), write \(c_H(Z)\) for the infimum of the
numbers \(D\) for which a map \(f\) into a Hilbert space satisfies
\[
 \|x-y\|\le\|f(x)-f(y)\|\le D\|x-y\|\qquad (x,y\in Z).
\]
We put \(c_H(Z)=\infty\) if no such map exists. For a separable
domain and Hilbert target one may pass to a linear embedding with
the same bounds by the differentiation theorem of Heinrich and
Mankiewicz \cite{HM}, see \cite[Theorem 2.4]{Kalton}. Here one only
needs an estimate on a cube, which we include.

\begin{lemma}\label{lem:distortion}
For every \(Z\), \(C_2(Z)\le c_H(Z)\).
In particular, if \(2\le p\le\infty\), then
\[
 C_2(\ell_p^d)=c_H(\ell_p^d)=d^{1/2-1/p}.
\]
\end{lemma}

\begin{proof}
Given \(x_1,\ldots,x_d\in Z\) and \(f\) as above, let
\(g(t)=f(\sum_i t_ix_i)\) on \(\R^d\). Convolve \(g\) with smooth nonnegative
mollifiers of integral one supported in \(B(0,\epsilon)\).
The resulting \(g_\epsilon\) converge uniformly to \(g\) on
\(Q=[0,1]^d\). In each
direction \(\sigma\in\{-1,1\}^d\), convolution preserves the upper
bound \(D\|\sum_i\sigma_i x_i\|\) on the difference quotients.
The inner product identity for sign averages gives
\[
 \sum_i\|\partial_i g_\epsilon(t)\|^2
 =2^{-d}\sum_\sigma\|Dg_\epsilon(t)\sigma\|^2
 \le D^2R(x_1,\ldots,x_d)^2 .
\]
Here \(Dg_\epsilon(t)\) denotes the derivative. Integrate over \(Q\).
On every segment of the cube parallel to the \(i\)th axis and of
length one, the integral of the \(i\)th summand is at least the
squared distance between the images of the endpoints, by
Cauchy--Schwarz. In the limit this distance is at least \(\|x_i\|\).
This proves the cotype estimate. In \(\ell_p^d\) the coordinate
vectors give the lower bound \(\sqrt d/d^{1/p}\). The identity into
\(\ell_2^d\) gives the matching upper bound.
\end{proof}

For a single block the two quantities to be separated are now explicit.
The coordinate vectors detect \(d^{\delta_p}\), whereas the first
test in \eqref{eq:K} involves only \((\log(2d))^{\delta_p}\).
Taking \(\delta_p\) of order \(1/j\) and \(\log d\) of order \(j^2\)
makes the former grow exponentially while the latter stays bounded.
We chose the parameters of Theorem~\ref{thm:main} so that
the two powers in the representation of Lemma~\ref{lem:layers}
also have simple forms.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Recall that \(E_j=\ell_{p_j}^{d_j}\), where
\(p_j=2+2/(2j+1)\) and \(d_j=2^{4j(j+1)}\). We have
\[
 \delta_{p_j}=\frac{1}{4(j+1)},\qquad
 (\log(2d_j))^{\delta_{p_j}}=(2j+1)^{1/(2(j+1))},\qquad
 d_j^{\delta_{p_j}}=2^j .
\]
Among \(2^r\) distinct indices at least one is at least \(2^r\).
Hence \(\beta(r)\le 1/(4\cdot2^r)\). Both suprema in \eqref{eq:K}
are finite, so Theorem~\ref{thm:blocks} gives \(\C_X<\infty\).
By restriction, \(\C_{E_j}\le\C_X\), while
\(c_H(E_j)=2^j\) by Lemma~\ref{lem:distortion}. Since the upper
bound is attained by the identity into \(\ell_2^{d_j}\), this is also
the Banach--Mazur distance. It follows at once
that \(c_H(X)=\infty\), and the blocks themselves give the negative
answer to the finite-dimensional question in \cite[footnote 19]{Status}.

For \(2\le p<\infty\) the smoothness inequality for \(\ell_p\)
\cite[Proposition 2.1]{Pinelis} reads
\[
 \tfrac12\big(\|x+y\|_p^2+\|x-y\|_p^2\big)
 \le\|x\|_p^2+(p-1)\|y\|_p^2 .
\]
Summing the inequalities for \(p_j\le8/3\) gives the same estimate
on \(X\) with coefficient \(5/3\) in front of \(\|y\|^2\).
For \(2\le p\le q<\infty\),
\[
 \left(\sum_i\|x_i\|_p^q\right)^{1/q}
 \le \left\|\left(\sum_i|x_i|^2\right)^{1/2}\right\|_p
 \le R(x_1,\ldots,x_n).
\]
Indeed the first inequality follows by replacing \(q\) by \(p\) and
then comparing the pointwise \(\ell_p\) and \(\ell_2\) norms. The
second follows by taking the expectation of the coordinatewise
squares in \(\ell_{p/2}\) and using the triangle inequality.
For a Hilbertian sum \(Z=(\bigoplus_j Z_j)_2\),
\begin{equation}\label{eq:equalconst}
 T_2(Z)=\sup_j T_2(Z_j),\qquad C_q(Z)=\sup_j C_q(Z_j).
\end{equation}
For type, sum the squares of the inequalities. For cotype, first
apply the triangle inequality in \(\ell_{q/2}\) to the sum over \(j\)
of the squared component norms, then apply cotype in each \(Z_j\).
The reverse inequalities follow by restriction.
For fixed \(q>2\) only finitely many \(p_j\) exceed \(q\), and these
blocks are finite dimensional. Thus \(C_q(X)<\infty\), whereas
\(C_2(X)\ge C_2(E_j)=2^j\) for every \(j\).
\end{proof}

Talagrand also asks whether a geometric argument can work beyond
Euclidean spaces \cite[Section 7, footnote 18]{Status}. For this
particular \(X\) we can construct the partitions directly using only
the geometry of norms and the volume argument of Section~\ref{sec:geom}.
We give the details to isolate the role of the two exponents.

In Lemma~\ref{lem:layers} take \(u=4\) and \(R=2\).
For \(E_j\) the parameters are \(h=2j+1\), \(J=j\) and \(s=j\).
Consequently
\[
 \left\|\sum_i c_i x_i\right\|_{p_j}
 \lesssim
 \left\|\sum_i c_i A_jx_i\right\|_2
   +2^{-j}\left\|\sum_i c_i B_jx_i\right\|_4 .
\]
The factor \(2^{-j}\) leaves room for a logarithmic loss in the
\(\ell_4\) term. Here is an elementary construction giving that loss.

Let \(P\) be the hull of zero and atoms \(v_i\in\ell_4^m\) satisfying
\eqref{eq:atoms}. Fix \(x=\sum_i\lambda_i v_i\) as in
Lemma~\ref{lem:transfer}. Set \(w_i=L_i v_i\), \(p_i=\lambda_i/L_i\)
and add \(w_0=0\), \(L_0=0\), \(p_0=1-\sum_{i>0}p_i\).
Then \(\sum_i p_iw_i=x\), \(\sum_i p_i\|w_i\|_4^2\le1\)
and \(\sum_i p_iL_i\le1\).
Starting at \(z=0\), choose an index minimizing
\(\|z+w_i-x\|_4^2+L_i\), then replace \(z\) by \(z+w_i-x\).
Indeed, for \(\phi(z)=\|z\|_4^2\), direct differentiation gives
\[
 \phi(z+y)\le\phi(z)+\phi'(z)y+3\|y\|_4^2 .
\]
For \(z\ne0\), the second derivative in direction \(y\) is at most
\(6\sum_l z_l^2y_l^2/\|z\|_4^2\le6\|y\|_4^2\), and the first derivative
is continuous at zero. Thus the weighted average of the quantities
being minimized is at most \(\|z\|_4^2+13\), since the linear terms
cancel and \(\sum_i p_i\|w_i-x\|_4^2\le4\).
After \(k\) steps this gives
\[
 \left\|\sum_{a=1}^k w_{i_a}-kx\right\|_4^2+
             \sum_{a=1}^k L_{i_a}\le13k .
\]
There are at most \(2^{13k}(1+\sum_{i>0}2^{-L_i})^k\le2^{14k}\)
possible words. Their averages cover \(P\) at radius \(\sqrt{13/k}\).
For \(k>m\), refine the cover at \(m\) by the volumetric bound
\((1+2k/m)^m\) per ball, reaching radius \(\sqrt{13m}/k\).
Use \(k=2^s\) and refine successively by the first covering ball
containing each point. The logarithm of the number of cells through
step \(s\) is \(O(2^s)\), so a constant shift of the levels suffices.
The cost is at most
\[
 C\left(1+\sum_{s\ge0}\min\{1,\sqrt m\,2^{-s/2}\}\right)
 \lesssim\log(2m).
\]
This proves \(\C_{\ell_4^m}\lesssim\log(2m)\) geometrically.
Combine all \(A_j\) into one Hilbert space, square the block estimates
and apply Lemma~\ref{lem:transfer} on finite partial sums. We obtain
\[
 \C_X\lesssim1+\sum_{j\ge1}2^{-j}\log\big(2(j+1)d_j\big)<\infty .
\]
The same parameters that give the distortion \(2^j\) thus yield
a summable error in the geometric construction.

We next determine exactly how the number of copies of each block
affects stability. Let \(M_j\) be arbitrary positive integers and set
\[
 X(M)=\left(\bigoplus_{j\ge1}\ell_2^{M_j}(E_j)\right)_2,\qquad
 Q(M)=\sup_{j\ge1}
 \big(\min\{d_j,\log(4M_j)\}\big)^{1/(4(j+1))}.
\]

\begin{theorem}\label{thm:repeat}
With absolute constants,
\[
 \EE_{X(M)}\asymp\C_{X(M)}\asymp Q(M).
\]
In particular \(X(M)\) is stable if and only if
\(\log\log(4M_j)=O(j)\).
\end{theorem}

\begin{proof}
Write \(Q=Q(M)\) and \(L_j=\log(4M_j)\).
For \(L_j\ge8\), take \(r=\min\{d_j,\lfloor L_j/2\rfloor\}\).
There are at least \(2^r\) copies of \(E_j\), each of dimension at
least \(r\). Thus Theorem~\ref{thm:blocks} gives
\(\EE_{X(M)}\gtrsim r^{\delta_{p_j}}\).
Since \(r\ge\min\{d_j,L_j\}/3\), this proves the lower bound.
The terms with \(L_j<8\) are bounded by an absolute constant.

Suppose \(Q<\infty\). Whenever \(2^j\le Q\), map all the copies of
\(E_j\) into Euclidean space by the identity scaled by \(2^{-j}\).
These maps are contractive and their inverses have norm at most \(Q\).
For \(2^j>Q\), we have \(L_j\le Q^{4(j+1)}\).
On each such block use Lemma~\ref{lem:layers} with
\(u_j=4(j+1)\) and \(R=4Q\), so that \(s_j=2j\).
As in \eqref{eq:sumlift}, all the Euclidean coordinates can be
combined, at cost \(O(Q)\). The remaining target for index \(j\) is
\[
 Y_j=\ell_2^{M_j}\big(\ell_{u_j}^{(j+1)d_j}\big).
\]
Since \(T_2(Y_j)\lesssim\sqrt{j+1}\) and
\(\log(2\dim Y_j)\lesssim(j+1)^2 Q^{4(j+1)}\),
Theorem~\ref{thm:dimension} gives
\(\C_{Y_j}\lesssim(j+1)^{3/2}Q^{2(j+1)}\).
Lemma~\ref{lem:transfer} therefore gives
\[
 \C_{X(M)}
 \lesssim Q+\sum_{2^j>Q}(4Q)^{-2j}(j+1)^{3/2}Q^{2(j+1)}
 \lesssim Q,
\]
where the last step uses \(Q<2^j\) inside the sum.
Finally,
\(\log Q=\sup_j\min\{j,\log L_j/(4(j+1))\}\),
which proves the criterion.
\end{proof}

For example, \(M_j=2^{2^j}\) still gives a stable sum, whereas
\(M_j=2^{2^{j^2}}\) gives \(\EE_{X(M)}=\infty\).
In both cases the smoothness inequality is unchanged, and
\eqref{eq:equalconst} gives exactly the same type \(2\) constant
and the same cotype constants for every \(q\ge2\).
The second space therefore admits the compact example of
Theorem~\ref{thm:compact} even though its cotype index is two.

Every \(X(M)\) embeds isometrically into \(\ell_2(X)\), by placing
each summand in a separate copy of \(X\). Hence the stable space
\(X\) of Theorem~\ref{thm:main} loses stability on passing to
\(\ell_2(X)\). The next section shows that every stable Banach space
which is not isomorphic to a Hilbert space has this property.
\section{A characterization of Hilbert spaces}\label{sec:rad}

The examples of Section~\ref{sec:lower} use many copies of each
direction. In a general Banach space one can obtain these copies
by adjoining independent signs. This leaves the norm of a single
vector unchanged and allows the norm of a sum to enter the estimate.

Let $X$ be a Banach space. Recall that $\Rad_m(X)$ is the space of sums
$\sum_{j=1}^m\varepsilon_j x_j$ with norm $R(x_1,\ldots,x_m)$.
Deleting any collection of terms is contractive by conditional
expectation. Denote by $T_2^{(r)}(X)$ and $C_2^{(r)}(X)$ the type
and cotype constants restricted to sequences of at most $r$ terms.
Let $d_H(X)$ be the infimum of the distortions of isomorphisms
of $X$ onto a Hilbert space, with value $\infty$ if there is no
such isomorphism.

\begin{theorem}\label{thm:rad}
For every integer $r\ge1$ let $M=2^{2r+18}$ and $N=2^{19r}$. Then
\begin{equation}\label{eq:radfinite}
  \max\{T_2^{(r)}(X),C_2^{(r)}(X)\}
       \lesssim \EE_{\Rad_M(X)}(N).
\end{equation}
Consequently, writing $A=\sup_{m,N}\EE_{\Rad_m(X)}(N)$, we have
\begin{equation}\label{eq:radchain}
 A\lesssim\sup_m\C_{\Rad_m(X)}
    \le\C_{\ell_2(X)}\lesssim d_H(X)\lesssim A^2 .
\end{equation}
In particular, convex-hull stability of $\ell_2(X)$ is equivalent
to $X$ being isomorphic to a Hilbert space.
\end{theorem}

\begin{proof}
Write $D=\EE_{\Rad_M(X)}(N)$. We first estimate the cotype constant.
Let $x_1,\ldots,x_r\in X$, put $a_i=\|x_i\|$ and
$S=\sum_i a_i^2>0$, and arrange the $a_i$ in nondecreasing order.
In \eqref{eq:syncT} use
\[
  m_i=16+\left\lceil r a_i^2/S\right\rceil,
  \qquad z_{i,j,b}=\varepsilon_{i,j,b} x_i ,
\]
with a different sign coordinate for each triple. Since
$m_i\le16+r$ and $\sum_i m_i\le18r$, the number of coordinates
is less than $2^{r+1}2^{16+r}\le M$, and $|T|\le N$.
Every vertex has norm $R(x_1,\ldots,x_r)$.

If two arrays in \eqref{eq:syncF} differ in $h$ positions in row
$i$, retaining just that row gives a sum of $2h$ independent
signed copies of $x_i/k_i$. Its norm is $a_i\sqrt{2h}/k_i$.
By Lemma~\ref{lem:sync},
\[
  \sqrt{rS}\le\sum_i a_i\sqrt{m_i}
      \lesssim \gamma_2(\conv T)
      \lesssim D\sqrt r\,R(x_1,\ldots,x_r).
\]
Thus $C_2^{(r)}(X)\lesssim D$. The choice of $m_i$ distributes the
available bits in proportion to the squared norms.

For type we reverse the roles of the vertices and their averages.
The vertices will involve just one direction each. Put
\[
 B=\sup_{1\le l\le2r}\
    \sup_{y_1,\ldots,y_l\in B_X}
      \frac{R(y_1,\ldots,y_l)}{\sqrt l}.
\]
Choose $l$ and $y_1,\ldots,y_l$ with
$R(y_1,\ldots,y_l)\ge 3B\sqrt l/4$. For every
$J\subset[l]$ with $|J|>3l/4$ we have
\begin{equation}\label{eq:retained}
 R((y_i)_{i\in J})\ge 3B\sqrt l/4-B\sqrt{l-|J|}
      \ge B\sqrt l/4.
\end{equation}
This is why we took the supremum over all lengths up to $2r$.

Take $m=\max\{16,\lceil\log l\rceil\}$ and form the set
\[
  T=\{\varepsilon_{i,b}y_i:i\in[l],\ b\in[2^m]\}.
\]
Since $l\le2r\le2^r$, we have $l2^m\le2^{16+2r}\le\min\{M,N\}$.
Also $\diam T\le2$ and $\log|T|\le2m$.
For each word $w$ of the code in Lemma~\ref{lem:code} with
$k=l$ consider the point
\[
   u_w=\frac1l\sum_{i=1}^l\varepsilon_{i,w_i}y_i\in\conv T.
\]
For two distinct words keep in $u_w-u_{w'}$ just the signs
$\varepsilon_{i,w_i}$ at positions where $w_i\ne w'_i$.
By \eqref{eq:retained} the distance is at least $B/(4\sqrt l)$.
A set of $L\ge2$ points separated by $t$ has $\gamma_2$ at least
$c t\sqrt{\log L}$, by taking the last level at which fewer than
$L$ cells are allowed. Since there are at least $2^{lm/8}$ words,
\[
  B\sqrt m\lesssim\gamma_2(\conv T)\lesssim D\sqrt m.
\]
This proves $B\lesssim D$.

Finally, given $x_i$ and $S$ as above, omit any zero vectors and
replace each $x_i$ by $l_i=\lceil r a_i^2/S\rceil$ copies of
$x_i/\sqrt{l_i}$. There are at most $2r$ terms of norms at most
$\sqrt{S/r}$. With independent signs let
$\xi_i=l_i^{-1/2}\sum_{j=1}^{l_i}\varepsilon_{ij}$. The definition
of $B$ gives
\[
  \left(\E\left\|\sum_i\xi_i x_i\right\|^2\right)^{1/2}
       \le B\sqrt{2S}.
\]
We have $\E\xi_i^2=1$ and $\E\xi_i^4\le3$, so
$\E|\xi_i|\ge1/\sqrt3$ by H\"older's inequality. Introducing
independent signs in front of $|\xi_i|$ and applying Jensen's
inequality in the magnitudes, we obtain
\[
  \left(\E\left\|\sum_i\xi_i x_i\right\|^2\right)^{1/2}
    \ge R((\E|\xi_i|\,x_i)_i)
    \ge 3^{-1/2}R(x_1,\ldots,x_r)
\]
by the contraction principle \cite{LT}. This proves the type
estimate in \eqref{eq:radfinite}.

Each $\Rad_m(X)$ embeds isometrically in $\ell_2(X)$ by listing the
$2^m$ values of a sign sum multiplied by $2^{-m/2}$. An isomorphism of
$X$ onto a Hilbert space acts coordinatewise on $\ell_2(X)$ with the
same distortion. The first three inequalities in \eqref{eq:radchain}
therefore follow from the elementary bound for finite sets and
Theorem~\ref{thm:geometric}. For the last one use
Kwapie\'n's theorem \cite{Kwapien,Yam} in the form
$d_H(X)\lesssim T_2(X)C_2(X)$ and let $r$ tend to infinity in
\eqref{eq:radfinite}.
\end{proof}

This proves Theorem~\ref{thm:character}. For spaces of type \(2\),
the proof gives the more precise estimate
\[
 d_H(X)\lesssim T_2(X)\sup_m\EE_{\Rad_m(X)} .
\]
Together with \eqref{eq:radchain} this gives
\(\sup_m\EE_{\Rad_m(X)}\asymp_D d_H(X)\)
for \(2\)-smooth spaces with smoothness constant at most \(D\).

The proof also gives a local form of the characterization.
It suffices that the ambient space contain enough copies of each
finite-dimensional subspace, with a uniform distortion.

\begin{corollary}\label{cor:copies}
Let \(X\) and \(Z\) be Banach spaces. Suppose that for every
finite-dimensional subspace \(E\subset Z\) and every \(m\ge1\)
there is a linear embedding of \(\ell_2^m(E)\) into \(X\) with
distortion at most \(D\). Then
\[
 \max\{T_2(Z),C_2(Z)\}\lesssim D\EE_X,\qquad
 d_H(Z)\lesssim D^2\EE_X^2 .
\]
In particular, if \(X\) satisfies the above embedding hypothesis with \(Z=X\)
and \(\EE_X<\infty\), then \(X\) is isomorphic to a Hilbert space.
\end{corollary}

\begin{proof}
For each finite-dimensional \(E\subset Z\), the space \(\Rad_k(E)\)
embeds isometrically in \(\ell_2^{2^k}(E)\).
Thus \(\EE_{\Rad_k(E)}\le D\EE_X\) for every \(k\), since linear
maps commute with convexification. Apply \eqref{eq:radfinite} to
\(E\) and take the supremum over \(E\). Kwapie\'n's theorem gives
the second inequality.
\end{proof}

For a single block the size of this effect can be computed. Let
\(2\le p\le\infty\), \(M=2^{2d+18}\) and \(N=2^{19d}\).
The \(d\) coordinate vectors in \(\ell_p^d\) give
\(C_2^{(d)}(\ell_p^d)\ge d^{1/2-1/p}\). Conversely, comparison with
the Euclidean norm costs at most \(d^{1/2-1/p}\).
It follows from \eqref{eq:radfinite} and \eqref{eq:radchain} that
\[
 \EE_{\Rad_M(\ell_p^d)}(N)
 \asymp \C_{\ell_2(\ell_p^d)}
 \asymp d^{1/2-1/p}.
\]
For fixed \(2<p<\infty\), compare this with the logarithmic bounds
in \eqref{eq:mainrate}. On the blocks \(E_j\) of Theorem~\ref{thm:main}
the original constants are uniformly bounded, whereas the constants
after adjoining signs grow as \(2^j\).

\smallskip
\noindent\textbf{Use of generative AI.}
Astra 6.3 carried out the mathematical development and wrote the entire
present manuscript in response to questions and directions from the authors.
Astra 6.3 Pro reviewed the arguments repeatedly. The authors have a basic
understanding of the main constructions but have not independently checked
and understood every proof. No formal verification has been undertaken.

\end{document}